\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Unconditional arithmetic quantum unique ergodicity for spherical cusp forms on Sp6 at full level},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem*{incidencelemma}{Incidence lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\et}{\mathrm e}
\newcommand{\calP}{\mathcal P}
\newcommand{\calA}{\mathcal A}
\newcommand{\calD}{\mathcal D}
\newcommand{\calF}{\mathcal F}
\newcommand{\fh}{\mathfrak h}
\newcommand{\fn}{\mathfrak n}
\newcommand{\fa}{\mathfrak a}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Gram}{Gram}
\DeclareMathOperator{\htp}{ht}

\title{Unconditional arithmetic quantum unique ergodicity\\
for spherical cusp forms on $\Sp_6$ at full level}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle
\begin{abstract}
We prove arithmetic quantum unique ergodicity for full-level spherical
cusp forms on the symplectic group of degree three. For normalized
joint eigenfunctions of the invariant differential operators and the
ordinary spherical Hecke algebras at every finite prime, the mass
measures converge weakly to invariant probability as the Laplace
eigenvalue tends to infinity. Every ordered frame limit, averaged
over the compact centralizer of the limiting diagonal, is Haar
probability. We allow repeated and zero spectral coordinates, impose
no bound on finite Satake parameters and exclude no cuspidal packets.

Comparing Hecke translates at different heights prevents escape of
mass and excludes a fixed nonzero real isotropic subspace whose
image under the frame is rational on a set of positive limiting mass.
With one moving pair the diagonal has a four-dimensional kernel.
If the conditional measures on expanding leaves lacked translation
symmetry, two-sided returns would force the frame to carry a fixed
symplectic plane to a rational plane. We rule this out by estimating
moments where the projector is integral. For every sufficiently large
prime and each auxiliary spectral point, one of three Hecke operators
has variance bounded away from zero and fourth centered moment at
most a constant times its variance squared. We give closed formulas
in specializations with trivial $\Sp_4$ factor.
\end{abstract}

\section{Introduction}\label{sec:statement}

We prove equidistribution for spherical Hecke--Maass cusp forms
at full level in degree three. Let
$G=\Sp_6(\R)$, $\Gamma=\Sp_6(\Z)$, $K=\mathrm U(3)$ and put
\[
 X=\Gamma\backslash G,\qquad
 Y=X/K=\Sp_6(\Z)\backslash\Sp_6(\R)/\mathrm U(3).
\]
We denote invariant probability and its projection by $m_X$ and $m_Y$,
respectively, and take the Laplacian to be positive. For any vague
limit $\mu$ on $X$ of the ordered frame measures of
Section~\ref{sec:frames}, the surviving mass and the Haar coefficient
are defined before normalization by
\[
              \lambda=\mu(X),\qquad c=\sup\{s\ge0:\mu\ge s m_X\}.
\]
On a finite cover we use its invariant probability in the same definition.

\begin{theorem}[Full-level spherical arithmetic QUE]\label{thm:main}
Let $\psi_j$ be smooth spherical cusp forms of norm one on $X$, joint
eigenfunctions of the invariant differential operators on $G/K$ and
of the ordinary spherical Hecke algebra of $\Sp_6$ at every finite
prime. Suppose that their Laplace eigenvalues tend to infinity.
Then every ordered frame limit satisfies
\[
                         c=\lambda=1.
\]
In particular, for every bounded continuous function $f$ on $Y$,
\[
 \lim_{j\to\infty}\int_Y f\,|\psi_j|^2\dd m_Y=\int_Y f\dd m_Y .
\]
\end{theorem}

All spectral directions are allowed, including those on the walls
of the Weyl chamber where coordinates coincide or vanish. We make no
Ramanujan or genericity assumption and exclude no CAP forms or other
cuspidal packets. The principal congruence cover used below is fixed
once and for all. On it we consider only pullbacks from full level,
and the Hecke hypothesis holds at every prime, including those
dividing the auxiliary level. We make no assertion for arbitrary
higher-level forms, for varying level, for sums across distinct Hecke
eigenspaces, or for $\Sp_{2g}$ with $g\ge4$, although some of the
local formulas and parts of the reduction hold in general rank.

There are two questions about a frame limit. How much mass remains
in the quotient, and what forces the remaining measure to be Haar?
The first leads us to compare Hecke translates at different heights
in each of the three maximal parabolics
(Sections~\ref{sec:gaps}--\ref{sec:local}). We mark an isotropic
subspace of the corresponding dimension and maximize a weighted
tail over a single joint eigenspace. This gives uniform tightness.
For the second question we use the same comparison on a fixed band
of heights. It rules out the possibility that
the frame carries a fixed nonzero real isotropic subspace to a
rational subspace on a set of positive limiting mass. What makes
the second application possible is that the Hecke equations, in
vector form, persist both in the limit and under conditioning on
shared labels (Section~\ref{sec:frames}).

To identify the limit we first seek a nontrivial unipotent symmetry.
When two or three pairs of coordinates move, a count of arithmetic
returns and an estimate for conditional entropy give
such a symmetry (Sections~\ref{sec:amplify}--\ref{sec:leaves}).
The difficulty with one moving pair is that the diagonal has a
four-dimensional symplectic kernel. Its centralizer contains $\Sp_4$,
and the loss in the count is already apparent over $\Fp$ for odd $p$.
A skew diagonal with distinct nonzero eigenvalues on the moving pair
and zero on the kernel preserves $2(p+1)(p^2+1)$ Lagrangians.
With a weight of $p^{-3}$ this gives no saving. We show in
Section~\ref{sec:last} that if symmetry fails, returns in both time
directions force the image of the moving plane under the frame to
be rational.

It is important here that we can exclude such a symplectic plane
before we know that there is any unipotent symmetry. In
Sections~\ref{sec:plane} and~\ref{sec:moments} we do so directly
from the vector equations. We expand powers in the ambient Hecke
algebra before restricting the endpoints to the locus where the
projector is integral. At each auxiliary spectral point we choose one
of three Hecke operators whose variance is bounded away from zero
and whose fourth centered moment is bounded by a constant times
the square of its variance. These bounds exclude the plane, giving
the missing symmetry in the one-pair case. We can then apply
Section~\ref{sec:algebra} in that case as well. By Ratner's theorem
and the algebraic argument there, any non-Haar part would give
either an isotropic mark or a symplectic plane, on passing to the
perpendicular in the case of a symplectic four-space. We have
excluded both possibilities.

On the modular surface the two questions were settled by
Lindenstrauss~\cite{L}, who identified the limit up to its mass,
and Soundararajan~\cite{S}, who proved nonescape. In higher rank the
microlocal lifts of Silberman and Venkatesh~\cite[Thm.~1.6]{SV} and
Silberman~\cite[Thm.~1]{Si} exhibit the dependence of diagonal invariance
on the spectral direction. At a wall some of the diagonal flows
may be lost. The equidistribution theorem of \cite[Thm.~1.1]{SVe} concerns
nondegenerate sequences in the prime-degree division-algebra setting.
For the relation between entropy and Hecke operators at one finite
place we refer to Shem-Tov~\cite[Thms.~1.1--1.2]{ST}, and for higher-rank
diagonal actions to Einsiedler and Lindenstrauss~\cite[Thm.~1.1]{EL}. The Hecke
asymptotics of Finis and Matz~\cite{FM} concern spectral families.
Here we need control of each sequence even when there is only one
diagonal flow.

The hyperbolic four-manifold problem illustrates a further distinction.
Even after the homogeneity result of Shem-Tov and Silberman
(\href{https://arxiv.org/abs/2402.18218}{arXiv:2402.18218}, 2024),
one must control both escape into the cusp and concentration on
exceptional subgroups. The work of de Faveri and Shem-Tov treats
nonescape (\href{https://arxiv.org/abs/2405.04221}{arXiv:2405.04221},
2024) and uses amplification to exclude concentration for the Pitale
family (\href{https://arxiv.org/abs/2603.01817}{arXiv:2603.01817},
2026). Here too, counting the returns to a subgroup
can lose the entire gain from amplification, as the Lagrangian
count above shows.

Our preprints on $\SL_3$ and $\Sp_4$ state
equidistribution for fixed congruence groups and fixed irreducible
compact types under their respective differential and Hecke
hypotheses~\cite{PWthree,PWfour}. For full-level spherical forms on
split $\SL_d$, \cite{PWd} states convergence to probability for
$d=4,5$ and identifies the finite part of a vague limit in prime
dimensions $d\ge7$, allowing loss of mass there.

Our split $G_2$ paper~\cite{PWGtwo}, released the same day, shares
the passage from marked cusp tails and conditional return estimates
to translation symmetry and rational marks. For $\Sp_6$ the local
comparisons in Section~\ref{sec:local} must control nonconstant
radical modes at three parabolics. In Sections~\ref{sec:plane}
and~\ref{sec:moments} the split $\Sp_4\times\Sp_2$ calculation
requires a choice of column because the first variance can vanish.
Section~\ref{sec:last} uses returns at consecutive integers to
identify a single rational projector. The proof uses no result
from any of these companion papers. Section~\ref{sec:end} lists
the external inputs.

\begingroup
\small
\tableofcontents
\endgroup

\section{The congruence cover and local normalization}\label{sec:level}

For the local arguments it is convenient to work on a smooth quotient.
We fix $N\ge3$, say $N=3$, and write
\[
 \Gamma(N)=\ker\big(\Gamma\longrightarrow\Sp_6(\Z/N\Z)\big),
 \qquad X_N=\Gamma(N)\backslash G .
\]
With invariant probability on $X_N$ the pullback is isometric.
The principal congruence subgroup is torsion-free by Minkowski's
lemma. Indeed, for an odd prime $l\mid N$, or for $l=2$ if $4\mid N$,
an element of prime order $r$ would have
the form $I+l^a A$ with $A$ nonzero modulo $l$, $a\ge1$ and $a\ge2$
if $l=2$. The first nonconstant term of its $r$th power has strictly
lower $l$-adic valuation than all later terms, a contradiction.
At $p\nmid N$ we realize each ordinary unramified operator for $\Sp$
by rational symplectic matrices integral outside $p$ and congruent
to $I$ modulo $N$. The local operator at $p$ is given by a single
spherical double coset for
$K_p=\Sp_{2g}(\Z_p)$ with counting measure on its cosets. The operator
acts as the identity at level primes and commutes with the deck group,
so it descends to full level. Eigenfunctions of any larger commuting
algebra containing these operators suffice.

We use only primes satisfying
\[
                    p\ \text{odd},\qquad p\equiv1\pmod N .
\]
The prime number theorem in arithmetic progressions for fixed
modulus~\cite{Davenport} gives $\gg P/\log P$ such primes in
$[P/2,P]$, hence also in $[\sqrt P,P]$, and their reciprocal sum
diverges. We can use the auxiliary multiplier-$p$ correspondence $T$
with integral representatives $r\equiv I\bmod N$, acting on $G$
after division by $\sqrt p$. The transpose uses the symplectic adjoint
$r^\sharp=pr^{-1}$ with the same congruence. We assume no eigenvalue
for $T$. A product of two steps divided by $p$ has identity level
action and belongs to the $\Sp$ algebra.

We explain the choice of coset representatives, since we shall also
need it in a parabolic. Reduction of $\Sp_{2g}(\Z)$ onto
$\Sp_{2g}(\Z/m\Z)$ is surjective by local symplectic elimination
and the Chinese remainder theorem. Indeed, elementary symplectic
operations clear a primitive column and then its partner, leaving
the remaining pairs to be treated by induction. Every full-level
representative with multiplier $1\bmod N$ and $p$-power denominators
can thus be left adjusted to be $I\bmod N$. Two adjusted representatives
equivalent at full level are equivalent at level $N$. For symplectic
rational lists one can equally use density of the integral principal
group in $K_p$ and the diagonal Cartan representatives. There is one
coset per specified local lattice, also for composite lists with
multiplicity counted by paths.

For a rational parabolic a full-level integral symplectic change of
basis puts the isotropic subspace in standard position. We can then
make the adjustment \emph{inside} that parabolic. The integral Levi at level
$N$ has the corresponding principal congruence factors and the
unipotent coordinates have step $N$. For determinants $p$ and its
powers, the congruence $p\equiv1\bmod N$ allows determinant-one
adjustments.
Conjugating back preserves the identity congruence. No assertion about
an arbitrary lift of a measure from full level is needed.

We shall use the following normalization of the spherical basis.
Let $e_i,f_i$ be symplectic partners. For a decreasing nonnegative
integral type $\mu=(a_1,\ldots,a_g)$, let $C(\mu)$ be the spherical
sum for the diagonal with paired exponents $\pm a_i$, weighted by
\[
              p^{-\rho\cdot\mu},\qquad \rho=\rho_g=(g,g-1,\ldots,1).
\]
We write $Z=C(1,0,\ldots,0)$. The weight of $T$ is $p^{-g(g+1)/4}$.
In every rank the unweighted $Z$-neighbors are self-dual lattices
whose intersection has index $p$ on each side. Each is obtained
from a line modulo $p$ by retaining its perpendicular modulo $p$
and adjoining a lift of a generator divided by $p$. The $p$ possible
lifts modulo the retained lattice give degree $p(p^{2g}-1)/(p-1)$.
Self-duality gives reversibility and all $C(\mu)$ are self-adjoint.

By Satake's isomorphism~\cite[Thms.~2, 3, 5 and \S9]{Sat} and Macdonald's formula
\cite[Ch.~IV, (4.1.2)]{Mac}, the above weight gives the monic
Hall--Littlewood polynomial $P_\mu$ of dual type $B_g$ at $q=p^{-1}$
in torus coordinates $z_1,\ldots,z_g$. Its leading orbit sum has
coefficient one. In a fixed finite range of types the coefficients
are bounded and tend to those of the irreducible $\SO(2g+1)$
characters as $p\to\infty$.
The inverse triangular changes are bounded as well. Indeed one may
expand the Weyl symmetrization with factors
$(1-p^{-1}\et^{-\alpha})/(1-\et^{-\alpha})$ for the positive dual
roots, dividing by the stabilizer Poincar\'e polynomial. Fixed products
therefore have uniformly bounded coefficients in the normalized basis,
with supports contained in a fixed finite set. These coefficients are
nonnegative by counting. The bounds hold even for large eigenvalues.

\section{Cusp gaps and a local polynomial}\label{sec:gaps}

To measure depth in the cusp we distinguish the isotropic subspace
spanned by short vectors whenever there is a gap in their lengths.
At a frame $g_0$ let $\Lambda=g_0^{-1}\Z^{2g}$ and let $\ell$ be
its shortest length. We mark a rational isotropic $k$-plane,
$1\le k\le g$, with primitive lattice $L$ in $\Lambda$, and use
counting measure on the marks over the frame quotient. The mark over
$\Gamma(N)g_0$ is the image under $g_0^{-1}$ of a rational isotropic
subspace in standard coordinates. We denote by $r$ the last successive
minimum of $L$. In the symplectic perpendicular of the plane we
project off the plane using the Euclidean metric. Symplectic basis
completion shows that the projected lattice is symplectically
unimodular. If $h$ denotes its minimum, with $h=1$ when $k=g$, the
gap is
\[
                             D=\frac{\min(1,h)}r .
\]

Outside the marked plane a lattice vector has length at least
$\min(h,1/r)$ in the nonmaximal case, and at least $1/r$ in the
maximal case. Indeed, outside the symplectic perpendicular it has
nonzero integral pairing with one of $k$ independent vectors of length
at most $r$. Thus for $D>2$ the mark is unique at its dimension, being
the span of the shortest $k$ independent vectors.

Conversely, let $l_i$ be the successive minima of $\Lambda$ truncated
above at one, and put $l_{g+1}=1$. If $l_{k+1}/l_k>2R$ with $R$
sufficiently large in terms of $g$, there are $k$ independent vectors
of length at most $l_k<1$. Their span is isotropic by integral pairing.
Reducing a lift along these vectors shows that the quotient minimum,
when defined, is at least $l_{k+1}-kl_k/2$. Hence $D>R$.
Multiplying the ratios gives
\[
                    \ell<(2R)^{-g}\ \Longrightarrow\
                    D>R\ \text{for some mark}.
\]

For $R\ge3$ let $S_{k,F}(R)$ be the integral of $|F|^2$ over
$D>R$, summed over all mark orbits. We abbreviate this to $S_k$ when
$F$ is understood.
For a unit cusp form this tail is at most one by uniqueness of the
mark. It is continuous since scalar Levi dilation makes each level
set of $D$ Haar null. It also decreases rapidly for each such form.
Indeed $D>R$ implies $\ell<1/R$, and reduction theory~\cite{BHC}
bounds $\ell^{-1}$ by a power of the height on a reduced Siegel set.
The differential equations give finiteness under the center, and
the forms are $K$-fixed. To see that they have moderate growth,
we use local elliptic estimates on a fixed ball in $G/K$. These
bound the value at $gK$ by a constant depending on the eigenvalue
times the lifted local $L^2$ norm. Overlaps of a translate $g\Omega$
of a fixed compact
lift are bounded by the number of integral matrices in
$g\Omega\Omega^{-1}g^{-1}$, polynomial in $\norm g+\norm{g^{-1}}$.
Individual rapid decrease on Siegel sets therefore applies to these
smooth cusp forms~\cite{HC}, \cite[Thm.~A]{MS}.

The unmarked sets $\ell\ge\varepsilon$ are compact, with representatives
and inverses bounded by $C\varepsilon^{-C}$ for $0<\varepsilon<1$.
This follows by completing shortest vectors successively and
reducing lifts.
At each symplectic quotient the shortest length is at least $\sqrt3/2$
times the preceding one by reduction along the shortest vector, and
is bounded above in its fixed dimension by the volume bound. In the
successive triangular factorizations we may reduce the real unipotent
coordinates in bounded fundamental sets. A fixed finite set of left factors
accounts for the cover.

The advantage of the marked space is that the gap transforms simply
under dilation. For the $k$-mark let $a=\diag(pI_k,I,p^{-1}I_k)$
in parabolic order and write $U_0$ for the unipotent radical. The
real map $a$ expands its two possible weight spaces by $p$ and $p^2$.
For $\omega=\omega_k=(1^k,0^{g-k})$ the sum of the radical weights,
counted with multiplicity, is $d=2\rho\cdot\omega$. We set
\[
                   UF(g_0)=p^{-d/2}F(ag_0),\qquad B=U^*.
\]
The underlying map multiplies $D$ by $p$ and gives a covering of
degree $p^d$. Indeed $a$ commutes with the Levi and conjugates the
integral radical into a subgroup of that index. Thus $U$ is an
isometry and $BU=1$. The operator $B^j$ sums evaluations at
$a^{-j}ng_0$ with weight $p^{-jd/2}$ over representatives $n$ of
the right cosets of the conjugated integral radical in the integral
radical. Equivalently one averages the fractional radical before
$a^{-j}g_0$ with this sum normalization. Integral conditions include
level $N$.

The projections $Q_j=U^jB^j$ average over the enlarged lattice
$a^{-j}U_0(\Z,N)a^j$ relative to the original one. The projections
at different primes commute, as do $B$ at one prime and $Q_j$ at
another. In ordered root coordinates, multiplication adds the first
coordinates and adds central coordinates with an integral bilinear
correction. The coset lists at two primes fill the same joint
enlargement by coprime residue decomposition. Moving a list past a
dilation gives successive digits in that list. Once the first
coordinates are fixed the central correction is a fixed offset, and
the same calculation applies with squared denominators. Equivalently,
one can work on the product of the two local compact open groups.
Normality of the integral radical in the enlargement is unnecessary.

For Haar measure $Q_\infty=\lim_j Q_j$ projects onto the constant
term on radical fibers. The increasing union of fractional lattices
is dense, so translation continuity on local lifts makes an invariant
$L^2$ function constant there. Cuspidality kills this projection even
after a gap cutoff. These arguments apply on every marked orbit.
There are finitely many since the full group is transitive and the
level subgroup is normal of finite index.

\subsection{The exact identity}\label{sec:exact}

The adjoint of the dilation satisfies a polynomial relation on the
pullback of an eigenfunction. To describe it, let $W$ be the signed
permutation group. For the unramified character at $p$ we put
\[
 F_{p,k}(X)=\prod_{v\in W\omega}(1-z^vX)
  =\sum_{i=0}^{m}c_{p,k,i}X^i,\qquad
 m=2^k\binom gk,\quad z^v=\prod_i z_i^{v_i}.
\]
The orbit uses distinct vectors. On the pullback $F$ of an eigenfunction
to the marked space we have
\begin{equation}\label{eq:exact}
                            F_{p,k}(B)F=0 .
\end{equation}
The same identity holds for a compatible marked section. In the
marked application this means a finite-norm section satisfying the
spherical equations with the mark transported along each branch,
on every sheet, including those where its value is zero.
Section~\ref{sec:common} constructs such sections from shared events.

To prove the identity we give the upper Iwahori $I$ inside the inverse
image of the marked parabolic modulo $p$ volume one. We use the
Iwahori--Matsumoto length and quadratic relations~\cite[Thms.~2.16, 3.3, 3.5]{IM} and
Bernstein's presentation in \cite[Props.~3.6, 3.7, 3.11]{Lus}
for the commutation relation, bases and center, respectively.
For dominant $\omega$ the translation is
$\Theta_\omega=p^{-d/2}\one_{IaI}$, of length $d$ in the affine
Weyl group. By length additivity its $j$th power is the normalized
translation for $j\omega$.
Representatives of $Ia^jI/I$ are given by $na^j$ with $n$ in the
integral upper radical modulo its conjugate by $a^j$. Indeed the
Levi Iwahori commutes with
$a$, and the opposite congruence radical lies in its expanded conjugate
by ordered Iwahori decomposition. Inverting for evaluation gives exactly
the $B^j$ list above. Residue lifting permits integral $n$ of step $N$.

The Bernstein elements satisfy $\Theta_v\Theta_w=\Theta_{v+w}$.
The coefficients of $\prod_{v\in W\omega}(1-\Theta_v X)$ are central
by Bernstein's center theorem, and the product vanishes at
$X=\Theta_\omega$ since $-\omega\in W\omega$. On the spherical
corner the invariant Laurent polynomial in the translations acts
by the same polynomial in the Satake parameter, with the normalization
of Section~\ref{sec:level}. Inverting all coordinates has no effect.
Right multiplication by the spherical idempotent therefore proves
\eqref{eq:exact} using only the spherical equations.

On the quotient these are identities of finite sheet products. One
can impose the Iwahori condition at $p$ and use rational representatives
integral elsewhere and $I$ modulo $N$. Density of the integral
principal group at $p$ and diagonal translations give representatives
with coset equality tested locally. No individual Iwahori eigenvector
is required. In the presence of a geometric mark we work on the
full cover of marks, transporting the mark on every branch. The parabolic lists for $B$
keep the reference mark fixed. Two lifts of a local endpoint differ
on the evaluation side by an integral level element acting
simultaneously on frame and mark. Thus the entries agree before norms
are taken, including rational branches carrying a zero section.

\section{Weighted shifts with errors}\label{sec:weights}

We shall use the isometry of the preceding section for $k=1,2$.
For $k=3$ it will be convenient to use its square root, given by
$\diag(pI,I)/\sqrt p$ with weight $p^{-3}$, which dilates the
symmetric radical by $p$. The evaluated gap thus increases by a
factor $\upsilon$, equal to $p$ for $k=1,2$ and $\sqrt p$ for $k=3$.
We continue to denote the adjoint by $B$, so that~\eqref{eq:exact}
involves $B^2$ for $k=3$. The projection and coprimality statements
follow as before, or by additive residue decomposition.

For a finite-norm exact marked section of Section~\ref{sec:common}
the infinite projection also vanishes. On this projection the original
polynomial would annihilate a vector for a unitary operator. A nonzero
projection would give a finite-dimensional invariant space and a
unitary eigenvector. The cutoff identity for $B$ makes the squared
integrals of that vector equal on all disjoint dilates of $1\le D<\upsilon$,
which is impossible.

A sufficient condition on the original polynomial would be
\begin{equation}\label{eq:suff}
 \max_i |c_{p,k,i}|^2\le C P^\theta\quad
 \text{on at least }P^\eta\text{ primes},\qquad \theta<\eta .
\end{equation}
We make no unconditional claim for~\eqref{eq:suff}. Bounds below
one half on the individual exponents alone would not suffice. For instance, the formal list
$z_i=p^{2/5}$ gives the coefficient of $X^2$ in
the line polynomial as
$3p^{4/5}+9+3p^{-4/5}$. Its square exceeds the available prime count
despite all three individual exponents being below one half. We
make no assertion about the global realizability of this example.

We therefore allow the polynomial to depend on the sizes of the
three column eigenvalues, at the cost of an error in the equation.
For primes in $[P/2,P]$ as in Section~\ref{sec:level} we use a common
degree bound $m$, padding with zeros. At the maximizing scale $R$
defined below, with $S=S_k$ and $F$ the unscaled pullback,
the required bounds for some fixed $\epsilon>0$ are
\begin{equation*}\tag{4.A}\label{eq:adapt}
 \begin{gathered}
 d_0=1,\qquad \max_i |d_i|^2\le p^{0.96},\\
 \Big\|\sum_{i=0}^m d_iB^iF\Big\|_{D>R}\le p^{-\epsilon}\sqrt{S(R)} .
 \end{gathered}
\end{equation*}
The first bound allows $\theta=0.96$ and, for example, $\eta=0.98$.
For a finite-norm marked section we normalize the total norm to one
and require the same residual bound on the entire space, with right
side $p^{-\epsilon}$.
Section~\ref{sec:local} establishes both forms of~\eqref{eq:adapt}.

The maximization must allow the eigenfunction to vary within its
joint eigenspace. Let $\mathcal E$ be the full-level joint cuspidal
eigenspace of the given form. Its infinitesimal character and trivial $K$-type are
fixed, so cuspidal finiteness~\cite[Thm.~1.7]{BJ} makes it finite
dimensional even before imposing the Hecke equations. Applying the
individual tail estimates to a basis gives uniform decay on its unit
sphere. Thus, unless the tail vanishes identically, we can maximize
$S_{k,F}(R)/f(R)$ over this entire sphere and $R\ge3$, where
\[
 M\ge\max(10m,100),\qquad P=R^{1/M},\qquad
 f(R)=R^{-\delta}(1+\log R)^b .
\]
Here $\delta>0$ is sufficiently small and the fixed integer $b$
sufficiently large. If the maximizing $R$ is large, we have
$\sigma=\delta-b/(1+\log R)\in(0,\delta)$. For $0<|l|\le m$,
\begin{equation}\label{eq:decay}
 \frac{f(R\upsilon^l)}{f(R)}
 \le \upsilon^{-\sigma l}\exp(-\kappa b),\qquad
 \kappa=\frac{1}{100M^2}.
\end{equation}
Indeed $|l\log \upsilon/(1+\log R)|$ lies between $1/(4M)$ and $1/4$,
and $\log(1+x)\le x-x^2/3$ in this range of absolute values.
To compensate for the change in height we weight the coefficients
with a positive exponent,
\[
 w_{p,i}=|d_i|^2\upsilon^{+\sigma i},\qquad
 \left|\frac{d_i}{d_j}\right|^2
     =\frac{w_{p,i}}{w_{p,j}}\upsilon^{+\sigma(j-i)} .
\]
For the original step and coefficients the weights are
$|c_{p,k,i}|^2p^{+\sigma i}$. We group the primes according to
simultaneous dyadic ranges for $\max(1,w_{p,i})$, treating one
separately. Some group contains $L\gg P/(1+\log P)^{m+1}$ primes.
If $W_i$ are its upper endpoints, with $W_0=1$, the choice
$m\delta<\min(0.01,\epsilon)$ ensures that even with the positive
power we have $W_i\le L$ for large $P$.

The point of grouping primes in this way is to control the number
of preimages of a given level under the shifts. The commuting
projections $Q_j-Q_{j+1}$ at the $L$ primes split $F$ into
multilevels $\mathbf e$. We first impose the common cutoff
$D>R/P^m$ to ensure finite norm, since the projections preserve
gap cutoffs. The squared masses $M_{\mathbf e}(R)$ sum to $S(R)$.
With $b_i(\mathbf e)=\#\{p:e_p\ge i\}$ we choose $j$ to maximize
$W_j b_j(\mathbf e)$, preferring index zero in a tie. The maximum
is at least $L$, and a clipped value cannot improve on index zero.
Consequently $w_{p,j}\ge W_j/2$.

For each $p$ with $e_p\ge j$ we project to output level $e_p-j$,
retaining the other levels, on $D>R\upsilon^j$. The operator $B$
kills level zero and lowers higher levels isometrically. Moreover,
\[
                  \one_{D>H}B^i=B^i\one_{D>H/\upsilon^i}.
\]
We denote the unit multi-index by $\mathbf u_p$ and the projected
residual by $\mathcal R_{p,\mathbf e,j}$. Cauchy--Schwarz gives
\begin{equation}\label{eq:shift}
 M_{\mathbf e}(R)\le
 2m\sum_{i\ne j}\left|\frac{d_i}{d_j}\right|^2
 M_{\mathbf e+(i-j)\mathbf u_p}(R\upsilon^{j-i})
 +\frac{2\norm{\mathcal R_{p,\mathbf e,j}}^2}{|d_j|^2}.
\end{equation}
We now average over $b_j(\mathbf e)$ primes and sum over $\mathbf e$.
For fixed $i,j$ the new index $\mathbf e'$ has at most
$b_i(\mathbf e')$ preimages, each satisfying
\[
 W_i b_i(\mathbf e')\le W_i(b_i(\mathbf e)+1)
                     \le 2W_jb_j(\mathbf e).
\]
Thus after averaging the coefficient is at most
$8m \upsilon^{+\sigma(j-i)}/b_i(\mathbf e')$. Passing to the smallest
threshold in the group of primes changes the power by at most
$2^{m\delta}$, and~\eqref{eq:decay} cancels it at that threshold.
The sum is therefore at most
\[
                 8m^2(m+1)2^{m\delta}\exp(-\kappa b)S(R).
\]
For the residual we have
\[
              \frac{1}{b_j(\mathbf e)|d_j|^2}
                     \le \frac{2P^{m\delta}}L .
\]
For fixed $p,j$ the residual projections are orthogonal. The total
error is $O(P^{m\delta-2\epsilon})S(R)$. For $b$ large enough the
main factor is below $1/2$, contradicting maximality at large $R$.
The maximizing location is therefore bounded, which gives a uniform
power tail after a slight decrease of $\delta$ to absorb the logarithm.

For a marked unit section the same argument is simpler. We may start
with any fixed band $0<a\le D\le b'$ of positive mass. We may now put
$\sigma=0$ and repeat the projection and preimage argument, shifting
both endpoints in~\eqref{eq:shift}. For $i\ne j$ the union of the
shifted bands over the group of primes has mass tending to zero as
$P\to\infty$, since it moves to zero or infinity. The residuals
contribute $O(P^{-2\epsilon})$. This contradicts positive mass even
when the coefficients grow, without any moment assumption on the
section.

\section{Local estimates at the three parabolics}\label{sec:local}

\subsection{The model and cutoff estimates}\label{sec:model}

We turn to the construction of the approximate polynomial at each
of the three parabolics. The same three column operators enter in
all cases. We denote them by $Z,Y_2,Y_3$, in the order
$C(1,0,0),C(1,1,0),C(1,1,1)$, and their eigenvalues by $z,d,h$.
Here $z$ is a single scalar. The multiplier step satisfies
\begin{equation}\label{eq:Tsquare}
 T^2=Y_3+\alpha Y_2+\beta Z+\gamma I,\qquad \alpha,\beta,\gamma=O(1).
\end{equation}
An endpoint of column length $j$ has as many intermediate lattices as
there are Lagrangians in dimension $2(3-j)$. The endpoint lattice
multiplied by $p$ has isotropic image of dimension $j$ on reduction.
The intermediate Lagrangian must contain that image and lie in its
perpendicular, which suffices by duality. Counting pairs with a line
gives $\prod_{i=1}^s(p^i+1)$ Lagrangians in dimension $2s$. The
normalization multiplies this count by $p^{-6+\rho\cdot\omega_j}$,
where $\omega_0=0$. Thus
\[
                   e=h+\alpha d+\beta z+\gamma\ge0 .
\]

The use of the multiplier requires some care, since we have assumed
no eigenvalue for it. Let $F_0$ attain the maximum on the unit sphere
of $\mathcal E$ in Section~\ref{sec:weights}. The correspondence $T$ descends to
full level by the coset adjustment of Section~\ref{sec:level}. Its
rational similitudes permute rational parabolics and transport their
constant terms, so it preserves cuspidality. It commutes with the
invariant differential operators and with the ordinary Hecke sums
by commutativity of the spherical similitude algebra. Thus $T$
preserves $\mathcal E$, and adjunction and~\eqref{eq:Tsquare} give
$T^*T=T^2=eI$ there.

If $e>0$, the vector $G=TF_0/\sqrt e$ belongs to the same unit sphere.
On the base we form $F_\pm=(F_0\pm G)/2$. Then
$TF_\pm=\pm\sqrt e\,F_\pm$, and for every required threshold $r\ge3$,
\[
 \begin{aligned}
 S_{k,F_\pm}(r)^{1/2}
 &\le \tfrac12\big(S_{k,F_0}(r)^{1/2}+S_{k,G}(r)^{1/2}\big)\\
 &\le \big(S_{k,F_0}(R)f(r)/f(R)\big)^{1/2}.
 \end{aligned}
\]
The first inequality is the triangle inequality for the tail
seminorm. The second is precisely where we need maximality over
both vectors and thresholds. Only now do we pull back to the marks.
Either summand may vanish. What matters for the contradiction is
the mass of their sum.

For an exact compatible mark, $F_0$ is already a marked unit section.
The same adjunction and commutation on transported sheets give
$\norm{TF_0}^2=e$ and the same splitting, with $\norm{F_\pm}\le1$
and no maximization. If $e=0$, adjunction gives $TF_0=0$ directly
in either setting. Below $F$ denotes the vector under consideration
and $\tau$ its signed eigenvalue when a sign is needed. The splitting
is local to the prime.

Throughout this section an estimate $O(L)$ for a vector at a cutoff
means that its norm on $D>R$ is at most $CL$ times the input norm
on $D>R/p^C$, for a fixed finite enlargement exponent. For signed pairs one may add the two
input norms. An operator of bounded norm whose sheets change $D$ by
factors in $[p^{-C},p^C]$ may be used on either side of an estimate
by increasing $C$. Radical projections preserve the gap. All bounded
compositions of the Levi changes below have this propagation by
inclusion between $p^C$ and $p^{-C}$ times the lattices in the two
Levi blocks. This convention applies at every shifted threshold where
the input is finite. At a large maximum we divide by $\sqrt{S(R)}$.
Maximality then bounds the enlarged norms by $Cp^{C\delta}$ provided
$M$ exceeds twice all enlargement exponents. For finite-norm marks
the estimates hold on the whole space without enlargement loss.
The number of operations is fixed before we choose $M,\delta$.

We next describe the Hilbert spaces on which the changes of lattice
act unitarily. For a fixed mark let $P$ have radical $N_0$ and Levi
$\GL_k\times\Sp_{6-2k}$, allowing normalized similitudes when
specified. We denote the horizontal radical lattice by $L$, leaving
the center lattice understood. We work with vectors invariant under
the integral radical and the integral Levi. At times we drop the
former invariance, retaining compact Levi invariance for the lattice
sums. A star denotes Hilbert adjoint. The construction will apply
also to the singular measures of Section~\ref{sec:common}.

A Levi move $m$ acts by unitary transport before averaging. In lattice
direction, inverse to rational evaluation, the transported vector is
fixed by $mN_0(\Z_p)m^{-1}$. A spherical Levi sum uses one move per
Levi lattice with the ordinary Levi weight. Averaging on the left
over $N_0(\Z_p)$ gives the compression. The unitary normalization
includes the real covering degree. For example a positive dilation with enlarged
lattice of index $p^a$ has evaluation factor $p^{-a/2}$.

The following change of variables explains why we may count at either
end of a correspondence even when the measure on frames is singular.

\begin{incidencelemma}[Transport on marked covers]
For a rational parabolic mark $m$ let $\Lambda$ be its level stabilizer.
For split lists we use the ambient level group instead, counting
the marks over each frame. We give the compact closure $K_0$ of
$\Lambda$ at $p$ volume one. For each open subgroup $J$ of $K_0$
let $\Lambda_J$ be its inverse image in $\Lambda$ and
$\mathcal D_J$ a fundamental set for $\Lambda_J\backslash G$.
On the lift let $\varpi$ be a quasi-invariant reference measure and
$\iota_r(g)$ the isometric identification from the fiber at $rg$
to that at $g$, with the composition law for pullbacks.
We write $J_r=\mathrm d\varpi(r\,\cdot)/\mathrm d\varpi$.
Sections are equivariant under their level group with the density
square root included. For a rational move $r$ integral away from $p$
and trivial at level $N$ (normalized at infinity in the similitude
case), suppose $J$ is small enough that $J'=rJr^{-1}$
lies in the compact group at $r\cdot m$. Then
\[
 \begin{aligned}
 \norm{F}_J^2&=\vol(J)\int_{\mathcal D_J}\norm{F(g,m)}^2\dd\varpi(g),\\
 (U_r F)(g,m)&=
 \left(\frac{\vol(J')}{\vol(J)}J_r(g)\right)^{1/2}
       \iota_r(g)F(rg,r\cdot m)
 \end{aligned}
\]
give compatible norms and unitary transport from level $J'$ to $J$,
with the sum over $m$ understood in the split case.

For a complete Levi or split lattice list of type $\delta$, let
$e:x\to y$ run over the labels at the root $x$ and $U_e$ transport
from $y$ to $x$. With root integrals in these norms, the two
marginals satisfy
\[
 \int_x\sum_{e:x\to y}\norm{U_e F(y)}^2
   =\int_y\sum_{e^\vee:y\to x}\norm{F(y)}^2
   =d_{\delta^\vee}\norm F^2=d_\delta\norm F^2 ,
\]
where $d$ counts unweighted labels. The first equality holds also
for sections depending on the edge, with the label reversed.
We choose bases at a root with probability Haar law. Conditional
on $\beta$ carrying the model edge $(o,ao)$ to $(x,y)$,
the common basis at $y$ is $\beta'=\beta a$ for the reversed
edge $(o,a^{-1}o)$. It has the reverse conditional Haar law.

In particular, in a symplectic four-space let $M,R$ be self-dual
neighbors, $E'=p^{-1}R$ and $S$ a Lagrangian enlargement of $R$
containing $M+R$. For values $b_R(S)$ transported from $S$ and
projected to $E'$-invariants, including the center, we have
\[
 \begin{aligned}
 \int_M\sum_{R\sim M}\Big\|\sum_{S\supset M+R} b_R(S)\Big\|^2
     &=p\int_R\norm{I_R b_R}_2^2,\\
 \int_R\sum_S\norm{b_R(S)}^2
     &=\int_S\sum_{E'\in\mathcal L(S)}\norm{\Pi_{E'}v(S)}^2 .
 \end{aligned}
\]
Here $v$ is the input and $\mathcal L(S)$ consists of the preimages
of Lagrangians in $p^{-1}S/S$ for the form rescaled to be perfect.
Likewise $S\in\mathcal L(R)$ and $I_R$ is line--Lagrangian incidence
in $p^{-1}R/R$. Thus a primitive projection sum of cost $O(p)$
gives a squared norm bound of $p^{-3}p(2p)O(p)=O(1)$ off constants
at weight $p^{-3/2}$. For an output cutoff the complete sums
on enlarged root sets give upper bounds.
\end{incidencelemma}

\begin{proof}
For a parabolic mark $K_0$ is the semidirect product of the integral
radical with the determinant-one and symplectic compact Levi factors. The
integral $\GL$ determinant is one since $N\ge3$, and elementary
generators and residue lifting give density. In the ambient case
$K_0=K_p$ by Section~\ref{sec:level}. In either case
$[\Lambda:\Lambda_J]=1/\vol(J)$. Passing to a smaller subgroup
multiplies the fundamental-set integral by its index, since
equivariance makes the squared norm times $\dd\varpi$ invariant.
Conjugation by $r$ carries the level group to the one at $J'$ by
the local conditions, so $r\mathcal D_J$ is a fundamental set there.
The factor $J_r$ changes variables in the integral. Before the
volume correction the squared norm ratio is $\vol(J)/\vol(J')$.
The ratios telescope, as do the density factors by the chain rule.
This proves the assertion on the isometric direct limit, giving
$p^{-d/2}$ for the dilation of Section~\ref{sec:gaps}.

For a finite list a principal subgroup in the intersection of the
required levels lets us retain all labels separately.
For split lists we restrict the ambient edges to integral projectors
at both ends and the specified types on the two summands. These
conditions reverse with the edge.
Changing variables on each edge interchanges the two sums,
also for inner products by polarization. For the compact basis
group $K_b$ the edge stabilizers are
$K_b\cap aK_ba^{-1}$ and $K_b\cap a^{-1}K_ba$.
Conjugation by $a^{-1}$ identifies them and carries probability
Haar to probability Haar. They have equal index since conjugation
preserves Haar volume on the reductive factors. The radical volume
has already entered $U_r$. Thus choosing $\beta a$ transports
all the labels together, with no change in the degree.

For the first reversal in the example, $S$ has index $p^2$ over
both $M$ and $R$, with the same condition
$p\langle S,S\rangle\subseteq\Z_p$. At fixed $R$ the line
$(M+R)/R$ has $p$ lifts to $M$ by Section~\ref{sec:level}, each
giving the same row of $I_R$. Paths to $S$ differ by an integral
change of basis on the fixed input. For the second reversal,
$pS\subset R\subset S$ makes $E'/S$ Lagrangian by self-duality of
$R$. In $(R,S)\leftrightarrow(S,E')$ the inverse is $R=pE'$. The scale
change is unitary. The bounds $\norm{I_R|_{\one^\perp}}^2\le2p$
and $O(p)$ for the primitive projection sum are proved in
Section~\ref{sec:incidence}. A restriction on $M$ may be dropped
after retaining all reachable $R$, since each summand is a square.
We complete the rows there before separating constants, and enlarge
once more to the reachable $S$ for the second reversal.
\end{proof}

Translation on a fractional radical is unitary on a common normal
core. Vectors fixed by open subgroups give continuity on the local
closure. For orthogonal projections $\Pi_s$ onto the respective
ranges the row operator times its adjoint gives
\[
 \Big\|\sum_s\Pi_s U_s v_s\Big\|^2
 \le \Big\|\sum_s\Pi_s\Big\|\sum_s\norm{U_s v_s}^2 .
\]
Reversal bounds the last sum. In particular a zero-one incidence
sum with row and reverse column bounds $r,s$ has norm at most
$\sqrt{rs}$ by Cauchy--Schwarz.

For symplectic moves we use the local group with $\GL$ determinant
a power of $p$, adjoining the specified similitudes. Its compact Levi
kernel has determinant one. The multiplier gives an additional
discrete coordinate modulo scalar homotheties. In each class the
compact conjugation indices are computed in the kernel and radical.
For a product of square multiplier we divide by its scalar before
applying the symplectic rule. This requires only determinant-one
compact permutations of the lists,
without density of rational integral units in all $p$-adic units.

To see that every local parabolic lattice class lifts arithmetically,
we take diagonal coordinates with the given powers of $p$ and
approximate left integral Levi changes in determinant-one compact
groups. A diagonal unit stabilizing the diagonal lattice absorbs
extra unit determinants on the right. The fractional radical digits
lift independently in ordered coordinates. All choices may be
identity at level $N$ since
$p\equiv1\bmod N$. Parabolic Iwasawa decomposition describes the whole
lattice by the radical and Levi quotient. Equal endpoints even in a
composite list are tested by right integral membership in lattice
direction. Representatives differing by a right compact factor agree
on its fixed input. Thus entries in different lists may be compared
at a common endpoint separately on each orbit of rational marks.

On this larger space $U$ is bilateral. Differences of the projections
onto invariants under successive dilated radical lattices give
integer levels exhausting the nonconstant part. Indeed, as the
compact subgroups decrease, the union of the invariant spaces gives
dense smooth vectors in the direct limit. In the other direction
their intersection is the radical invariant space. All Levi moves
preserve that space and its orthogonal complement. Integral
compression $\Pi_+$ retains levels $0,1,\ldots$. We denote the
primitive projection at level zero by $P_0$. Once each level is
identified with the primitive one by dilation, a Levi sum commuting
with dilation has constant diagonals. If transported invariant lattices
are between levels $-a$ and $b$, only shifts between $-a$ and $b$
occur, by the corresponding inclusions for the inverse.

After compression $U,B$ denote the unilateral shifts. Operators
on primitive vectors repeated on all levels commute with both shifts.
Norm and propagation bounds for such a diagonal follow from those for
its block, since conjugating by $U^j$ scales both gap thresholds equally.
A bounded number of shifts requires only a bounded number of negative
levels. This also justifies local cutoffs for a pullback of infinite
total norm.

\subsection{Column lists and neutral coordinates}\label{sec:columns}

In parabolic order $E,W,E^\vee$, with $\dim E=k$, the radical has
coordinates $v:W\to E$ and a symmetric matrix $c$ on $E$.
The outer corner is $c$ plus the alternating quadratic correction
$\pm vJv^{\mathsf T}/2$, with $J$ the symplectic matrix on $W$ and
the sign determined by pairing convention. The other horizontal block
is the signed symplectic transpose. The commutator pairs horizontal
vectors into the symmetric center. Two is a unit at our primes.
For a line one may use central cross term $v^{\mathsf T}Jw$.

The lattices in the column lists have the form $nmL_0$ for $n$ in
the radical and $m$ a fixed Levi lattice representative. In a column
of length $j$ the exponents of $m$
are $0,\pm1$. Let $r,s$ count negative and positive $\GL$ exponents
in lattice direction, $t$ be the length of the symplectic column
in $W$, and $l=r+s+t$. The minimal contribution is $l$. At $j=l$
the bare term is the compression of the normalized Levi move. At
$j>l$ the additional terms arise from radical fractions in the
neutral coordinates, those with exponent zero in $E$ and $W$, of
overhang rank $j-l$. The overhang is the image of the new lattice
modulo the starting lattice. In a column it is killed by $p$ and
its rank is its residue-field dimension. The fractions occur between
the two integral radical averages with the extra factor
\begin{equation}\label{eq:weight}
       p^{\rho\cdot\omega_l-\rho\cdot\omega_j},\qquad
                  \rho\cdot\omega_i=i(7-i)/2.
\end{equation}

To justify this description we project along the parabolic flag.
The inclusions between $pL_0$ and $p^{-1}L_0$ give the exponent bound.
For exponents $a$ on $E$ and
$b$ on $W$, inspecting the paired blocks gives horizontal valuation
at least $\max(-1-b,-1+a)$. Integral left and $m$-conjugated integral
right operations remove entries down to valuation $\min(0,a-b)$.
Only $a=b=0$ leaves a free fraction. Removing all other horizontal
entries translates the symmetric coordinates with Jacobian one.
After this change an off-neutral symmetric entry $ij$ has lower bound
$\max(-1+a_i,-1+a_j)$ and is removable down to $\min(0,a_i+a_j)$.
Again there is no extra fraction. The remaining block splits from the
nonneutral diagonal, proving rank additivity.

With horizontal residual of dimension two on each side, the numerator
of $v$ modulo $p$ has rank at most one since the alternating square
correction must have no denominator $p^2$. Representatives can thus
be chosen with zero correction. With a line on either side the
correction also vanishes in the cases used here. On the neutral
radical we therefore take $v/p$ and outer symmetric fractions modulo
the integral lattice, allowing the central offsets from previous choices.

The multiplicities can be read off by integrating first in horizontal
and then in central coordinates. An off-neutral coordinate of root
weight $a$ on $m$ has volume
$p^{\max(0,-a)}$ in the allowed sum of the two lattices. Independent
left and right integral variables push probability to normalized
Haar there. After fixing horizontal choices, central parameters
have the same description up to translation, and central residues
are summed over the allowed set in reduced coordinates. This proves
the rule even when individual double cosets have different stabilizers.

For the bare term the number of radical sheets is the product of
these volumes divided by the volume of the conjugated compact radical.
The unitary evaluation factor removes half the signed exponent sum.
The remaining exponent is half the sum of absolute radical weights,
equal by partition of roots to $\rho\cdot\omega_l$ minus the Levi
half-sum on its sorted type. Changing $j$ gives~\eqref{eq:weight}.
For the multiplier step all diagonal weights are half units and root
weights are $0,\pm1$. The same removal with lower bound $-1/2$ in
place of $-1$ on lattice entries leaves no residual. Thus $T$ is the
compression of its full Levi list with Levi weights. One may equally
multiply similitude lattices by their common scalar.

We will need a few counts for the remaining fractions. A symmetric
rank-one numerator in dimension $n$ has $p^n-1$
possibilities, by choosing a line and one of $p-1$ nonzero coefficients.
Ternary rank two gives $O(p^5)$ choices by choosing the kernel.
A rank-one horizontal numerator contributes two plus the rank of
the symmetric corner on the quotient by its image, by row and column
elimination. For two against two there are $O(p^3)$ rank-one horizontal
matrices and $O(p^2)$ or $O(p^3)$ corners for resulting rank two or
three. The rank-two counts for one against four and one against two
are $O(p^5)$ and $O(p^3)$ respectively. Thus at trivial Levi all
extra column sums have bounded norm by~\eqref{eq:weight}.

\subsection{\texorpdfstring{T\kern0.06em w}{Tw}o incidence estimates for the horizontal radical}\label{sec:incidence}

For $k=1,2$ let $X$ denote the full Levi column of length one on $W$,
normalized by $p^{-\dim W/2}$, and $X_+$ its compression. On the
nonconstant part the two off-diagonals have bounded norm,
and there are no further diagonals. We first prove this bound and
then a stronger
comparison for $k=1$.

We decompose a primitive vector according to the additive character
on the center. Its depth $t$ is the largest integer such that it is trivial on
$p^{-t}$ times the integral center, allowing infinity. It is nonnegative
and $U$ increases it by two. At $t\ge2$ the denominator-$p$ horizontal
translations commute on this component. The primitive projection keeps
precisely the nontrivial characters. These correspond to nonzero
vectors in $W$ modulo $p$ for $k=1$, and to tuples of frequencies,
not all zero, for $k=2$.

A $W$-neighbor preserves central depth, so it suffices to estimate
$P_0XUP_0$ from level one to zero, testing the primitive range at a
vertex $M$ on depth at least two. The reverse shift is its adjoint.
After $U$ and neighbor transport the input is fixed by the horizontal lattice of
$E'=p^{-1}R$ for a self-dual neighbor $R$ of $M$ in $W$. In each
row $E'$ contains $M$ and the denominator-$p$ perpendicular of the
neighbor line $l$. Its remaining generator is
\[
             w/p^2+jf/p,\qquad j\bmod p,
\]
where $w$ lifts $l$ and pairs to one with $f$. The $p$ choices give
the $p$ lifts. A surviving horizontal tuple must be supported on $l$
and hence determines it. For fixed $l$ the sum of the range projections
over its lifts, compressed to these nontrivial characters, has bounded
norm independently of $p$.

Indeed, after imposing invariance by $l^\perp$ divided by $p$ and
by $M$ in each row, the remaining actions are $w/p^2$ and $f/p$ in each row.
At $t\ge3$ they commute and a nonzero tuple on $f/p$ permits at most
one $j$. This includes trivial center on all fractional translations.
At $t=2$ the commutator form on the two tuples is given by a nonzero
symmetric $k$ by $k$ matrix modulo $p$. We diagonalize it over $\Fp$.
Dropping all invariance conditions except those of one nondegenerate
pair increases each projection. For one pair the sum of all $p+1$
line projections in the twisted translation plane is
\[
                   I+p^{-1}\sum_v W(v)=I+R_1 ,
\]
where $W(v)$ denotes the symmetrically phased translation. Here $R_1$
is a self-adjoint involution. In the square the phase sum at every
nonzero displacement vanishes and at zero it is $p^2$.

At fixed $M$ we split the output according to its nonzero
denominator-$p$ character tuples. Different $l$ give orthogonal terms after removal
of the zero tuple. For a given line, duality and the projection bound
give $O(1)$ times the sum of the individual squares as a bound for
the squared norm. The incidence lemma of Section~\ref{sec:model}
then gives the reverse degree $O(p^{\dim W})$, which cancels the squared
normalization. Adjoint reversal proves the other bound.
This leaves the middle diagonal of $X$ unrestricted.

The stronger estimate for the line parabolic concerns the multiplier.
For $k=1$ let $A$ be the positive half of $T$. Its terms transport
from horizontal superlattices $S$ of $M$ with $S/M$ Lagrangian in
$p^{-1}M/M$ and center enlarged by $p$. Its Levi weight is
$p^{-3/2}$. The negative half is $A^*$, and
\begin{equation}\label{eq:lineA}
           A=H+UH^*,\qquad BA=A^*,\qquad T=A+A^*.
\end{equation}
Indeed the full adjoint is $U^{-1}A$ by complementary similitudes,
and the shifts are $0,1$. We use the same block $H$ on every level.
On the primitive
space $H$ increases finite central depth by one and preserves infinite
depth. Its norm is $O(\sqrt p)$. At depth at least two, each nonzero
output frequency belongs to $p+1$ Lagrangians, indexed by the lines
in the two-dimensional symplectic quotient of its perpendicular by
its span. At depth one the sum of their projections is
\[
 p^{-2}\left[(p+1)(p^2+1)I+(p+1)\sum_{v\ne0}W(v)\right].
\]
In dimension four $p^{-2}\sum_v W(v)$ is again a self-adjoint
involution. In either case the squared norm bound is $O(p)$.
Reversal contributes the Lagrangian degree, canceled by $p^{-3}$.

For a nonzero central character we define parity at depth $t$ by the
finite Heisenberg reflection
\[
          R_t=p^{-2t}\sum_{v\in p^{-t}M/M}W(v),\qquad R_0=I .
\]
The pairing of the finite translation group with its characters is
perfect. Summation of phases proves the involution identity as above.
The reflections agree on nested spaces of invariants at the same
central character. For invariance by an isotropic subgroup $J$, only
$J^\perp$ survives compression of the sum, and each element of
$J^\perp/J$ is counted $|J|$ times. The normalization changes by
exactly that factor. Since the compression is itself an involution,
the smaller space is preserved. The same proof through a common smaller
lattice shows that all transports and projections here preserve parity.

Let $W_0$ denote the primitive part at depth zero together with the
odd part at depth one, and also the projection onto this space. There
is no incoming $H$ on $W_0$. The comparison we need is
\begin{equation}\label{eq:comparison}
 \norm{Hv}\le C\big(\norm{H^*v}+\norm v+\sqrt p\,\norm{W_0v}\big).
\end{equation}
All norms on the right may use the fixed gap enlargement of
Section~\ref{sec:model}.

\begin{proof}
The contribution from $W_0$ is covered by the crude bound, since
$H^*W_0=0$. We may thus restrict attention to outputs of depth at
least three, of even parity at depth two, or of zero central
character. At $M$ write $v_S$ for the values
transported from Lagrangian superlattices. Before weighting, the output
is the primitive part of their sum. For each line $l$ only $S$ with
$l\subset S/M$ contribute to its nonzero frequency components.
We denote this partial sum by $x_l$ and let $\Pi_{E'}$ impose
invariance by $E'$ and its center. We claim
\begin{equation}\label{eq:reindex}
 \Big\|P_0\sum_S v_S\Big\|^2\le
 C\sum_l\sum_{E'\,\text{above }l}\norm{\Pi_{E'}x_l}^2 .
\end{equation}
At depth at least three we may use simultaneous characters of $w/p^2$
and $f/p$. Each nonzero character on $f/p$ gives exactly one solution
$j$ to the invariance condition. At depth two we impose the denominator-$p$
perpendicular. By the compression calculation for $R_t$ the remaining
translation plane has even reflection. On this space the $p$ projections
sum to $2I$ minus the $f/p$ line projection. This dominates the
projection onto nonzero $f/p$ characters, proving~\eqref{eq:reindex}
even if $x_l$ has a constant component.

We now apply the two reversals in the incidence lemma of
Section~\ref{sec:model}. With $R=pE'$ the condition on $S$ in $x_l$
is precisely $S\supset M+R$. At $R$ we have
$b_R(S)=\Pi_{p^{-1}R}v_S$, independent of the lift of $(M+R)/R$.
The first reversal therefore gives $p^{-3}\int_R p\,\norm{I_R b_R}_2^2$
for the weighted sum on the right of~\eqref{eq:reindex} before the
comparison constant. For a cutoff on $M$ this is an upper bound
on the enlarged set of $R$, with every incidence row complete.

Both degrees of $I_R$ are $p+1$. There are
$d_{\rm Lag}=(p+1)(p^2+1)$ Lagrangians. The constant part of
$p\,\norm{I_R b_R}_2^2$ is exactly
\[
 \frac{p(p+1)^2}{d_{\rm Lag}}\Big\|\sum_S b_R(S)\Big\|^2 .
\]
The prefactor is bounded. Weighted by $p^{-3/2}$ the full vector
sum is the level-one part of $Av$ in primitive coordinates. Indeed
the next enlargement contains $p^{-1}S$ for every $S$, so projection
there kills each primitive input. Bringing level one back by $B$
gives $H^*v$ by~\eqref{eq:lineA}.

On the orthogonal complement of the constants we have
$\norm{I_R|_{\one^\perp}}^2\le2p$. Indeed
$I_R I_R^{\mathsf T}=pI+\mathcal J_R$, where perpendicular incidence
$\mathcal J_R$ includes the diagonal. Counting common perpendiculars
gives $\mathcal J_R^2=p^2I+(p+1)\one\one^{\mathsf T}$.
Here we need the individual squares. The second reversal, from
$(R,S)$ to $(S,E'=p^{-1}R)$, gives
\[
 \int_R\sum_S\norm{b_R(S)}^2
 =\int_S\sum_{E'\in\mathcal L(S)}
              \norm{\Pi_{E'}v(S)}^2
 \ll p\norm v^2 .
\]
The inequality is the primitive projection sum of the depth
calculation above, with the input cutoff enlarged as in the lemma.
The contribution to the squared norm
is therefore $p^{-3}p(2p)O(p)=O(1)$, with no further neighbor degree.
Restoring the discarded $W_0$ part proves~\eqref{eq:comparison}.
\end{proof}

\subsection{The line}\label{sec:line}

We first apply the incidence estimates to the line parabolic.
Here $D$ denotes the gap and $[\,\cdot\,]_+$ denotes compression of
a bilateral expression as a whole. The lists and~\eqref{eq:lineA} give
\begin{equation}\label{eq:linecolumns}
 \begin{aligned}
 Z&=U+B+X_{+}+E,\qquad \norm E\le Cp^{-2},\\
 Y_2&=[UX+XU^{-1}]_{+}+A^*A-(1+1/p)X_{+}-cI+E'X_{+}+O(1),\\
 &\hspace{15mm}\norm{E'}\le C/p,\qquad c=(p+1)(p^2+1)/p^3 .
 \end{aligned}
\end{equation}
Here $E$ is the nonidentity center list at weight $p^{-3}$. The
bare $W$ column of length two comes from the $\Sp_4$ multiplier
square with intermediate degrees $1,p+1,(p+1)(p^2+1)$. Its compression
uses $A^*A$ since $A$ is positive in shift direction. For a single
$W$ pair the extra fraction for $Y_2$ is the nonzero denominator-$p$
center at relative weight $p^{-2}$, giving $E'$. At trivial Levi the
horizontal rank-one list is bounded by $O(1)$ as in
Section~\ref{sec:columns}. This accounts for all terms
in~\eqref{eq:linecolumns}. Replacing the mixed sum by
$(U+B)X_+$ introduces an error of $O(1)$ by the off-diagonal estimate.
Putting $a=d+(1+1/p)z$ and $M_1=\max(1,|z|,|a|)$ gives
\begin{equation}\label{eq:lineeq}
 \begin{aligned}
 A^*AF&=(a-z(U+B))F+O(1+M_1/p),\\
 eBF&=(1+B)^2A^*AF .
 \end{aligned}
\end{equation}
The second identity is exact since $BT=(1+B)A^*$ and
$A^*T=(1+B)A^*A$. On a signed vector these give
\[
           \tau A^*F=(1+B)A^*AF,\qquad \tau BF=(1+B)A^*F .
\]
The point of these identities is to control the size of the
multiplier in terms of the first two columns. For any fixed small
$u>0$ and sufficiently small $\delta$ at the maximum we claim that,
at large primes,
\begin{equation}\label{eq:ebound}
                         e\le\max(p^{0.44},p^u M_1).
\end{equation}

If the bound fails, the second identity expresses the backward
shift in terms of an operator of small norm. With the normalization
of Section~\ref{sec:model} we allow an extra factor $Cp^{C\delta}$
in what follows, using a fixed number of enlargements depending on
$u$. On each signed half separately, at all the required enlarged
thresholds, we have
\[
 \begin{aligned}
 BF&=LF+r,\qquad L=e^{-1}(1+B)^2(a-z(U+B)),\\
 \norm L&\le CM_1/e,\qquad \norm r\le C(1+M_1/p)/e .
 \end{aligned}
\]
In any $B^jF$ with fixed $j>0$ we substitute this formula for the
last $B$, use $BU=I$, and repeat on terms still having a $B$ on the
right. After $n$ substitutions on each unfinished branch, the finished
terms are multiples of $U^iF$, $i\ge0$, with total absolute coefficient
$O(M_1/e)$. Since $M_1/e\le p^{-u}$, choosing $n>4/u$ gives residual
norm
\begin{equation}\label{eq:iter}
 O\left(\frac{1+M_1/p}{e}+\left(\frac{CM_1}e\right)^n\right)
                      =O(1/e+1/p).
\end{equation}
In particular $BF$ is small. It remains to control the primitive component.

We begin with the projection onto $W_0$ within level zero. The equation
$\tau F=HF+UH^*F+A^*F$ and the first signed identity give
\[
 W_0F=W_0e^{-1}(1+B)(a-z(U+B))F+O(1/e+1/p).
\]
By~\eqref{eq:iter} and $W_0U=0$ the remaining scalar multiplying
$W_0F$ is $O(M_1/e)$, so $\norm{W_0F}=O(1/e+1/p)$.
Absorption here and below takes place at the original threshold,
since the surviving term is the identity. Also
$P_0HF=P_0(\tau F-A^*F)$ has norm $O(|\tau|+M_1/|\tau|)$.
On the primitive output,
\[
                    H^*P_0F=P_0A^*F-HP_0BF .
\]
In the expansion of the last term by~\eqref{eq:iter}, only the
constant term of the finished polynomial survives, and $H$ on the
residual costs $O(\sqrt p)$. Thus
\[
 \norm{H^*P_0F}\le C\big(M_1/|\tau|+\sqrt p(1/e+1/p)\big).
\]
Applying~\eqref{eq:comparison} to $P_0F$ and using the signed equation
again gives
\[
 \norm{P_0F}\le C\left(\frac{M_1}e+\frac1{|\tau|}
                    +\frac{\sqrt p(1/e+1/p)}{|\tau|}\right).
\]
Even $\sqrt p/e^{3/2}$ tends to zero by a fixed power since $e>p^{0.44}$.
Including $p^{C\delta}$, both $\norm{BF}$ and $\norm{P_0F}$ tend to
zero on each half for small enough $\delta$. Summing $F=P_0F+UBF$
over the two halves and using $\one_{D>R}U=U\one_{D>pR}$ for the
shifted part at a cutoff contradicts the normalization of their
sum to mass one. This proves~\eqref{eq:ebound}.

We can now choose the polynomial for the line. With $u=1/200$,
if $M_1\le p^{0.45}$ the original line polynomial
satisfies~\eqref{eq:adapt}. Its coefficients are bounded linear
combinations of $1,z,d,h$ by expanding the three factors
$1-(z_i+z_i^{-1})X+X^2$ and using triangularity for the columns.
Equations~\eqref{eq:Tsquare} and~\eqref{eq:ebound} then bound $h$.
If $M_1>p^{0.45}$ and $|z|\ge p^{-u}M_1$, we multiply~\eqref{eq:lineeq}
by $B$ and bring all terms to one side. The polynomial
\[
                    (1+B)^2[aB-z(1+B^2)]-eB^2
\]
has constant term one after division by $-z$. The coefficients are
$O(p^{2u})$ and the error is $O((1+M_1/p)/|z|)$. If $M_1>p^{0.45}$
and $|z|<p^{-u}M_1$, we may omit the $z$ term in the first equation
of~\eqref{eq:lineeq}. The resulting polynomial is $(1+B)^2-(e/a)B$ with error
$O(p^{-u}+1/M_1)$. This proves~\eqref{eq:adapt} for the line.

\subsection{The isotropic two-plane}\label{sec:two}

For the isotropic two-plane we shall use the boundedness of $A$,
the positive $\GL_2$ column. The notation applies both to the full levels
and to the unilateral restriction, with Levi weight $p^{-1/2}$.
On the nonconstant space,
\begin{equation}\label{eq:twoA}
             BA=A^*,\qquad A=H+UH^*,\qquad \norm A\le C .
\end{equation}
The first two identities follow from the $\GL_2$ adjugate and lattice
inclusions. For the diagonal $H$ each primitive output image is
invariant by the enlarged horizontal row $x/p$, the center $x$ times
the integral plane divided by $p$, and $x^2/p^2$, for the chosen
line $x$. At central depth zero the reduced central form has $x$ in
its kernel. At depth one its first nonzero digit vanishes quadratically
on $x$. At greater depth a nonzero horizontal frequency kills $x$.
In each case there are at most two possibilities. Decomposing by the
center and then, where applicable, by the commuting horizontal group,
we can therefore apply the squared norm argument of
Section~\ref{sec:incidence} to obtain~\eqref{eq:twoA}. Repeating
the diagonal and its adjoint also bounds the bilateral operator.

Here $X$ is the $\Sp_2$ row on $W$, with bounded off-diagonals.
Writing $J=A+A^*$ and $b=1+1/p$, we find that the $\GL_2$ mixed
type is $A^*A-bI$, since among $p+1$ successive line choices the
scalar has this normalized multiplicity. We shall prove
\begin{equation}\label{eq:twoeq}
 \begin{aligned}
 X_+F&=zF+O(1),\qquad |d|+|h|\le C(1+|z|)p^{C\delta},\\
 dBF&=zB(J+c_1)F+O(1),\\
 hBF&=zB(U+B+A^*A-b+c_2J+c_3)F+O(1),
 \end{aligned}
\end{equation}
where $c_1=(p^2-1)/p^2$, $c_2=(p-1)/p$ and
$c_3=p^{-3}(p^3-p^2)$. The last count follows by subtracting the
zero form and the $p^2-1$ rank-one forms from the $p^3$ binary
symmetric forms.
The scalar bound concerns the normalized maximizing vector or a
marked unit vector. The errors use Section~\ref{sec:model}.

The issue in deriving these equations is the effect of compression
at level zero. The first column $Z$ has the two $\GL$ terms, $X_+$
and a bounded
central list. In $Y_2,Y_3$ the bare terms with $W$ moving are
$JX$ and $(U+U^{-1}+A^*A-b)X$ before compression. Separate compression
introduces an error of $O(1)$ since each loss factors through an
off-diagonal of $X$ and the $\GL$ operators are bounded. The compressed full product
$A^*A$ is the product of the compressed operators since $A$ has
only nonnegative shifts.

We consider first the extra lists with $W$ moving.
On the bilateral nonconstant space let $P=\Pi_+$ and $P_-=I-P$.
For each extra list let $C_{\rm bare}$ be the weighted $\GL$ list,
and $C_{\rm ins}$ that same list with its label-dependent central
fractions and the extra weight~\eqref{eq:weight}. These insertions
sit between the integral radical averages. Since the $W$ moves
commute with them, we may place $X$ on the input side. With $X_+=PXP$ we have
\[
 P C_{\rm ins} X P
  =(P C_{\rm ins}P)X_+ + P C_{\rm ins}P_- X P .
\]
We need two bounds before applying $B$.

First, $P C_{\rm ins}P$ is bounded. At trivial $\GL$ type the
rank-one and rank-two lists have total weights $c_1,c_3$.
For a positive $\GL$ line the neutral central coordinate gives
$p-1$ nonzero fractions of weight $p^{-1}$, of total weight $c_2$.
On primitive output each central average is a contraction preserving
the kernel, quadratic-zero and horizontal frequency tests
of~\eqref{eq:twoA}. Thus the same sum over at most two possible
lines per character gives a bounded operator. On positive output
levels the fractional center acts trivially after projection.
Reversal of the line by the incidence lemma of
Section~\ref{sec:model} gives the bound for the negative list.

Second, $P_-XP$ is a bounded off-diagonal by
Section~\ref{sec:incidence}. The central factors preserve the
level projections. The only possible return is the positive
$\GL$ line from $-1$ to $0$. We conjugate this block by bilateral
dilation to the block from $0$ to $1$ and take its adjoint.
Each conjugated average is still a central contraction on its
label. On reversal the primitive range therefore satisfies the
adjoint line test of~\eqref{eq:twoA}, giving the same summed bound.
This proves that the omitted product is $O(1)$, also with a fixed
gap enlargement.

Now $B$ kills primitive output. On the remaining levels the scalar
counts give
\[
 B(P C_{\rm ins}P)=c_i B(P C_{\rm bare}P)
\]
with $(i,C_{\rm bare})=(1,I),(2,J),(3,I)$ for the rank-one, line
and rank-two lists respectively, combining the two line orientations.
Thus only bounded factors act on
the error in $X_+F=zF+O(1)$.

This accounts for all terms in which $W$ moves. When $W$ is
stationary all bare terms are bounded. At trivial $\GL$ type the
counts are those of Section~\ref{sec:columns}. For one positive $\GL$
line the neutral radical has a one-dimensional $E$ part and a
two-dimensional $W$ part. The extra rank-one center list contributes
$O(p^{-1})$ before the $\GL$ degree. The rank-two list has $O(p^3)$
fractions at weight $p^{-3}$. In this list conjugating the enlarged
row $x/p$ by neutral fractions can add a center of denominator $p^2$.
At depth at least two this acts trivially. At depths zero and one
the central tests on $x$ are unaffected. Thus the primitive output
estimate for $H$ persists. On output levels at least one the neutral
translations act trivially after projection since they lie in the
first enlarged radical. This gives a bounded multiple of the
corresponding projection of $A$. Reversal treats the negative $\GL$ line.
When both $\GL$ indices move, $E$ has no remaining neutral coordinates.
This exhausts the lists. Before multiplication by $B$ their bounded
coefficients on $X_+F$ and $F$ give the scalar estimate. After that
multiplication the displayed scalar counts give~\eqref{eq:twoeq}.

We now eliminate the Levi operators. If $|z|\le p^v$ for a small
fixed $v>0$, all three eigenvalues are bounded by $Cp^{v+C\delta}$.
Every original coefficient is a polynomial
of fixed degree in these eigenvalues with bounded coefficients by
signed permutation invariance and Section~\ref{sec:level}. Hence $v$
can be taken small enough for~\eqref{eq:adapt}, here and below.
In the complementary range we put
\[
             w=d/z-c_1,\qquad s=h/z+b-c_3-c_2w .
\]
Equations~\eqref{eq:twoA}--\eqref{eq:twoeq} give, up to errors
$O(1/|z|)$,
\[
 (1+B)A^*F=wBF,\qquad (A^*)^2F+(1+B^2-sB)F=0 .
\]
Indeed $BA^*A=(A^*)^2$. Since $B$ commutes with $A^*$, elimination
gives the constant-one polynomial
\[
                   (1+B)^2(1+B^2-sB)+w^2B^2 .
\]
Its residual is $O((1+|w|)/|z|)$ with fixed enlargements.
Both ratios in $w,s$ are $O(p^{C\delta})$ by~\eqref{eq:twoeq}.
This proves~\eqref{eq:adapt} for small enough $\delta$.

\subsection{The Siegel parabolic}\label{sec:siegel}

In the Siegel parabolic the half step $U$ of Section~\ref{sec:weights}
corresponds to one digit of the symmetric frequency. Let $A$ and $D_1$
be the positive first and second $\GL_3$ columns, each normalized by
$p^{-1}$. We repeat the coefficient operators on every level and
reserve $D$ for a diagonal operator in this subsection. We claim that
\begin{equation}\label{eq:diagonals}
 \begin{aligned}
 A&=H+UJ+U^2D^*,\\
 D_1&=D+UJ^*+U^2H^*,\qquad B^2A=D_1^*,\\
 \norm H&\le C\sqrt p,\qquad \norm J\le C/\sqrt p,\qquad \norm D\le C .
 \end{aligned}
\end{equation}
The adjugate gives the identities since the bilateral second column
is $U^2$ times the adjoint of the first. We prove the estimates and
the sharper comparison
\begin{equation}\label{eq:siegelcomp}
                    H=DH^*+O(1),\qquad H^*=D^*H+O(1).
\end{equation}

Since the symmetric radical is additive, we can decompose by its
characters, using the trace pairing for odd $p$. A frequency is
a symmetric form $Y$.
Integral invariance at a lattice $L$ in three variables means $Y$
is integral on $L$, with primitivity meaning nonzero reduction there.
Overlattices $M$ of index $p$ give the $A$ list. We use the lattice
in the variables of the symmetric tensors, so $Y$ at $L$ is the
restriction from $M$. This follows from conjugation
$X\mapsto mXm^{\mathsf T}$ and the trace pairing. Finitely many
digits suffice for each calculation.

For $H$ an extension line lies in the radical of the reduced form,
giving at most $p+1$ choices. The reverse degree is at most $p^2+p+1$.
For $D$ an entire plane lies in that radical, giving at most one
choice. For $J$ the restriction from $M$ is divided by $p$ to be
primitive at $L$. The extension line is isotropic for the resulting
form at $L$, and $L/pM$ is totally isotropic for the primitive form
at $M$. A nonzero ternary form has $O(p)$ zero lines by root counting
on affine charts and at most two totally isotropic planes since each
gives a linear divisor. The row and reverse bounds with weight
$p^{-1}$ prove~\eqref{eq:diagonals}.

For~\eqref{eq:siegelcomp}, only output of rank one modulo $p$ can
give an unbounded contribution to $H$. On the radical plane $W$
the next quadratic digit $Y/p$ is well defined. Unless it vanishes
identically there are at most two extension lines, again giving a
bounded contribution. When it vanishes let $E=L+p^{-1}W$, using lifts of $W$.
This is integral, primitive and the unique such plane enlargement.
The intermediate $M$ are exactly the integral line enlargements.

For fixed $E$ the possible $L$ correspond to lines $l\subset E/pE$
of nonzero quadratic value. Conversely each such $l$ gives this
configuration. The $M$ are planes containing $l$. We write $v_M$ for
entries transported to $E$, taking zero for imprimitive restriction to
$M$. In these coordinates $H$ is $p^{-1}$ times the line-plane
incidence applied to $v_M$, and $DH^*$ is $p^{-2}$ times the full
plane sum at each such $l$. Here $H^*$ uses every index-$p$
sublattice primitive for the frequency. Incidence has singular value
$\sqrt p$ off constants since distinct lines span one plane. On
constants the two normalized operators differ in norm by $O(1/p)$,
since the degree is $p+1$ and there are $p^2+p+1$ lines. We restrict
the output rows only after subtraction. Summation at $E$ then costs
$O(1/p)$ in squared norm times the individual squares. On reversal each
primitive $M$ has at most $p+1$ integral line extensions $E$.
This proves the first relation.

Further, $D^*D$ is diagonal with value $p^{-2}$ times the number
of nonisotropic lines at $E$, equal to $1+O(1/p)$. Uniqueness rules
out cross terms. Applying $D^*$ to the first relation gives the second.
In the presence of a cutoff we include all $E$ reached before
applying the full incidence bound.

We also need the commutation relations before compression. On
bilateral levels $A$ is normal, since the two $\GL_3$ spherical
columns and the central scalar commute there. Comparing the outer
and constant coefficients of the commutator gives
\begin{equation}\label{eq:commute}
             [H,D]=[H^*,D^*]=0,\qquad [H,H^*]=O(1).
\end{equation}
For $V=H$ or $H^*$ and $W=D$ or $D^*$ we have
\begin{equation}\label{eq:VW}
             \norm{VWv}\le C(\norm{Hv}+\norm{H^*v}+\norm v).
\end{equation}
For the commuting pairs this follows from~\eqref{eq:commute}.
For the other pairs, taking adjoints in~\eqref{eq:siegelcomp}
gives $H^*=HD^*+O(1)$ and $H=H^*D+O(1)$. The right side permits
the fixed gap enlargement.

We return to the compressed operators. The column rules give
\begin{equation}\label{eq:siegelcolumns}
 \begin{aligned}
 Z&=A+A^*+E,\qquad T=U+B+B(A+D_1),\\
 Y_2&=A^*A+D_1+D_1^*+c'(QA+A^*Q)+O(1).
 \end{aligned}
\end{equation}
Here $Q=UB$, $c'=1-p^{-2}$, and $E$ is $p^{-3}$ times the nonzero
rank-one symmetric translates. On positive levels it is the scalar
$c=1-p^{-3}$, and at level zero it has norm $O(1/p)$. For each line
the character sum is $p-1$ on a quadratic zero and $-1$ otherwise.
For $Y_2$ the mixed $\GL$ type is $A^*A$ less the bounded scalar
$(p^2+p+1)/p^2$. The rank-two neutral list is bounded. The remaining
positive $\GL$ line with a neutral rank-one binary translation has
relative weight $p^{-2}$. At a primitive output the reduced ternary
form kills the extension line and the binary quotient is nonzero.
By the same character sum the multiplier has absolute value $O(1/p)$.
With this extra factor the row and column estimate for $H$ bounds
the primitive output by $O(1)$. Positive output levels give the scalar
$c'=1-p^{-2}$ times the corresponding projection of $A$. In particular
the diagonal $H$ on these levels must be retained.

The inverse line contributes the adjoint. Since $Q$ commutes with $H$
and all other diagonals of $A$ are bounded, the neutral terms total
$c'Q(H+H^*)+O(1)$. In the expansion of $A^*A+D_1+D_1^*$ the only
unbounded terms apart from $H^*H$ have shifts $\pm2$ with coefficients
\[
 \begin{aligned}
 H^*D^*+H^*&=D^*(H^*+H)+O(1),\\
 DH+H&=D(H+H^*)+O(1)
 \end{aligned}
\]
by~\eqref{eq:siegelcomp}--\eqref{eq:commute}. All terms involving $J$
are bounded by~\eqref{eq:diagonals}, and no negative level is lost
inside $A^*A$. Since $(H+H^*)F=zF+O(1)$, we get
\begin{equation}\label{eq:siegelH}
                       H^*HF=dF+O(1+|z|).
\end{equation}

We use this estimate to derive scalar recurrences for the shift.
For a signed vector, with the sign included in $\tau$, we put
\[
 M_3=\max(1,|z|,|\tau|),\quad f=(1-B^2)F,\quad
 g(B)=\tau B-zB^2,\quad h_0(B)=z-\tau B .
\]
From $BT=I+B^2+B^2A+A^*$ and $B^2E=cB^2$ we obtain
\begin{equation}\label{eq:fr}
 \begin{aligned}
 H^*f&=g(B)F+r,\\
 r&=[-I+(c-1)B^2]F-(BJ^*+B^2D)f,\\
 Hf&=h_0(B)F+O(1).
 \end{aligned}
\end{equation}
The last line follows by applying $1-B^2$ to $(H+H^*)F$.
Thus $H^*f$ and $Hf$ have norm $O(M_3)$. For $V=H,H^*$ the term
$V(1-B^2)r$ is also $O(M_3)$ by~\eqref{eq:VW} on $f$ and
$\norm V\norm J=O(1)$. Applying $H$ to the first line and then
$1-B^2$, we obtain from~\eqref{eq:commute}, \eqref{eq:siegelH}
and the last line of~\eqref{eq:fr} that
\begin{equation}\label{eq:recD}
             [d(1-B^2)^2-g(B)h_0(B)]F=O(M_3).
\end{equation}

If the constant term is small we shall need another recurrence.
By~\eqref{eq:siegelcomp} on $Hf$ and $H^*f$, together
with~\eqref{eq:commute} and~\eqref{eq:siegelH}, we have
\[
                  \norm{H^2f}+\norm{(H^*)^2f}\le C(|d|+M_3)
\]
in the enlarged-norm convention. Applying $H^*$ in place of $H$
in the derivation of~\eqref{eq:recD} gives $g(B)^2F=O(|d|+M_3)$.
Also $h_0(B)F=Dg(B)F+O(1)$ by~\eqref{eq:siegelcomp}
and~\eqref{eq:fr}. Since the scalar polynomials commute with $D$,
two applications of this identity give
\begin{equation}\label{eq:recZ}
                         h_0(B)^2F=O(|d|+M_3).
\end{equation}

When $|\tau|=M_3>1$ we must also account for the boundary of the
unilateral shift. With $F^{[j]}=P_0B^jF$, equation~\eqref{eq:siegelcolumns}
gives
\[
                T=U(H^*+I+D^*)+B(H+I+D)+J+J^* .
\]
The level-zero equation bounds $HF^{[1]}$ by $O(M_3)$ and hence $H^*F^{[1]}$
as well by~\eqref{eq:siegelcomp}. Applying $H^*$ to that equation
and using~\eqref{eq:VW}, \eqref{eq:siegelH} and the norm of $J$ gives
\[
                  |\tau|\,\norm{H^*F^{[0]}}\le C(|d|+M_3).
\]
The same holds for $HF^{[0]}$ by~\eqref{eq:siegelcomp}. The first line
of~\eqref{eq:fr} at level zero gives $H^*F^{[2]}$ of size
$O(M_3+(|d|+M_3)/|\tau|)$, and likewise $HF^{[2]}$. At each of these
three levels both pure squares of $H,H^*$ on $F^{[j]}$ are $O(|d|+M_3)$
by~\eqref{eq:siegelcomp}, \eqref{eq:commute}, \eqref{eq:siegelH}
and the preceding bounds. Applying $H^*$ to the level-one $T$
equation now gives
\[
          |\tau|\,\norm{H^*F^{[1]}}+|\tau|\,\norm{HF^{[1]}}\le C(|d|+M_3).
\]

Finally $B^2U-UB^2=P_0B$. The commutator of $T$ with $1-B^2$ on
$F$ contributes only the level-zero output $(H^*+I+D^*)F^{[1]}$.
Its norm is $O((|d|+M_3)/|\tau|)$ and its image under $H^*$ is
$O(|d|+M_3)$. We apply $H^*$ to $Tf=\tau f$ plus this commutator.
The terms in $H^*Tf$ are $O(|d|+M_3)$ by the pure square bounds on
$f$, \eqref{eq:VW} and~\eqref{eq:siegelH}. This bounds
$|\tau|\,\norm{H^*f}$ and hence $|\tau|\,\norm{Hf}$ by the same
amount using~\eqref{eq:siegelcomp}. Using $Tf$ again gives
\begin{equation}\label{eq:recT}
                     \tau^2(1-B^2)F=O(|d|+M_3).
\end{equation}
All estimates in~\eqref{eq:siegelH}--\eqref{eq:recT} use the original
input norm on a fixed enlargement as in Section~\ref{sec:model}.
Division by $\tau$ occurred only for $|\tau|>1$.

These recurrences cover the following ranges. We take $v>0$ small
as in Section~\ref{sec:two}, decreasing it to cover the polynomial
degrees here. When $M_3\le p^v$ and $|d|\le p^{3v}$,
\eqref{eq:Tsquare} bounds $h$ and the original polynomial suffices.
Otherwise, if $|d|\ge M_3^2p^{-v/4}$, we divide~\eqref{eq:recD} by
$d$. The coefficients are $O(p^{v/4})$ and the error is $O(p^{-3v/4})$
or smaller. In the remaining case $M_3>p^v$. For $|z|=M_3$ we use
\eqref{eq:recZ} divided by $z^2$, and for $|\tau|=M_3$ we
use~\eqref{eq:recT} divided by $\tau^2$. The coefficients are then
bounded and the errors are $O(p^{-v/4})$.

If $e>0$ and the polynomial depends on the sign, its two versions
$D_\pm(B)$ give a common relation by multiplication. On $F_\pm$
we apply $D_\pm(B)$ first and then $D_\mp(B)$. The factors commute.
In the case of
\eqref{eq:recD} the second factor contributes $O(p^{v/4})$ against a
saving of $p^{-3v/4}$, and otherwise it is bounded. Adding the
results gives~\eqref{eq:adapt} for the unsplit vector with constant
term one and a fixed power saving for small $\delta$. For $e=0$
the single equation with $\tau=0$ suffices. No choice of signs
across primes is involved.

\subsection{Tightness and exclusion of isotropic marks}\label{sec:tight}

\begin{proposition}\label{prop:tight}
For the family in Theorem~\ref{thm:main} each $S_k(R)$ admits a
uniform power bound $S_k(R)\ll R^{-\delta'}$ with $\delta'>0$.
A nonzero finite-norm compatible section on an exact rational isotropic
mark as in Section~\ref{sec:common} is impossible.
\end{proposition}
\begin{proof}
It remains to see that the choices made at the three parabolics
can be made uniformly. The original degrees in $B$ are $6,12,16$.
All new scalar polynomials
have bounded degree. In the small-eigenvalue cases the degree of every
coefficient in the three column values is at most the maximum sum
of absolute exponents of a Laurent monomial before symmetrization,
hence at most $24$. Indeed signed orbit sums are symmetric polynomials
in the three individual sums of a coordinate and its inverse, by the
one-variable Chebyshev recurrence, and the column change is triangular.
Thus one may take $v=1/1000$, with $m$ large enough for all products.
Once $u,v$ and the iteration length are fixed, the propagation
exponents are determined. We can then choose $M$ and finally take
$\delta$ small enough to retain some $\epsilon>0$ in~\eqref{eq:adapt}
and meet the conditions in Section~\ref{sec:weights}. All constants
are uniform in the form.
The maximizing-scale and fixed-band arguments there give the two
assertions. Section~\ref{sec:gaps} now gives tightness.
\end{proof}

\section{Ordered frame limits and conditional measures}\label{sec:frames}

To use the preceding estimates on a limiting measure we need a
lift that retains the Hecke equations. We first construct the
lift and determine its diagonal invariance, paying particular
attention to singular spectral directions.

We use the trace metric and write $h_0$ for the inverse square root
of the positive Laplace eigenvalue. The tangent space $\mathfrak p$ consists
of symmetric Hamiltonian matrices and has dimension $d_0=g(g+1)$.
We identify $\mathfrak p$ with its dual by $\tr(\xi v)$ and use
the dual Lebesgue measures $\dd v,\dd\xi$ in trace-orthonormal
coordinates.
For a smooth real $K$-invariant compactly supported bump $b$ of squared
integral one, we set $b_h(v)=h^{-d_0/4}b(v/\sqrt h)$. With $h=h_0$ we put
\[
 J_h(g_0,\xi)=(2\pi h)^{-d_0/2}
  \int_{\mathfrak p}\exp(-\mathrm i\tr(\xi v)/h)
                         b_h(v)\psi(g_0\exp v)\dd v .
\]
Since $\psi$ is spherical and $b$ is invariant, we have
\[
              J_h(g_0 k,\Ad(k^{-1})\xi)=J_h(g_0,\xi)
              \qquad(k\in K).
\]
Cotangent tests are functions invariant under this simultaneous
change of frame and momentum. We integrate over frames with
probability Haar on the compact fibers. The squared packet has
total mass one by Plancherel. Its spatial
marginal agrees in the limit on compact tests with the original
probability since displacement is $O(\sqrt h)$. Plancherel applied
to one differentiated integrand and the Laplace energy bound the
momentum second moment. Integration by parts in the energy estimate
is justified by exhausting cutoffs of bounded gradient and absorption
of the mixed term. Thus vague limits have exactly the surviving spatial
mass, even in the presence of escape. For a zero limit we make no
rigidity assertion.

To determine the support and invariance of the lift we use invariant
operators with symbols $\tr(\xi^{2j})$, $1\le j\le g$, obtained by
contracting symmetrized covariant derivatives, formally symmetrizing
and scaling by $(-\mathrm i h)^{2j}$. The first eigenvalue is one.
For a nonzero packet limit, the leading product and commutator
formulas on compact cotangent tests give support on a joint level and
invariance under the corresponding Hamiltonian flows.

We give the kernel calculation, with the Taylor expansion carried
through degree $2g$. In a local
chart the change of frequency by the transpose of the averaged
derivative of the inverse exponential between the two kernel arguments
makes the phase the pairing of coordinate difference with frequency.
We take the center to be $y+\sqrt h\,w$ and the second argument to be $y-\sqrt h\,u$.
Derivatives in $y,w,u$ and frequency are uniformly bounded on compact
sets. The diagonal symbol is the test plus $O(\sqrt h)$, the metric
densities canceling by the normalized bump integral. Each Taylor
displacement becomes $h$ times a frequency derivative, costing at most
$h^{-1/2}$ before integration by parts. After up to $2g$ scaled
derivatives on either side the remainder is bounded by
\[
         C_L h^{(2g+1)/2}h^{-d_0}(1+|y-y'|/h)^{-L}.
\]
Its operator norm is $O(h^{(2g+1)/2})$. Let $a_h=a+O(\sqrt h)$
be the resulting left symbol for the test $a$ and $p_h=p_0+O(h)$
that of a scaled differential operator. These estimates hold with
fixed numbers of derivatives on compact sets. In the left symbol
product $\#$, the product rule and one frequency integration by
parts on the transposed side give
\[
 p_h\# a_h-a_h\# p_h
 =\underbrace{p_h a_h-a_h p_h}_{0}
   +\frac{h}{\mathrm i}\{p_0,a\}+O(h^{3/2}).
\]
Thus the same full scalar symbol cancels on both sides before
division by $h$. Multiplication by $\mathrm i/h$ leaves
Hamiltonian differentiation with error $O(\sqrt h)$ in expectations.
Compact cutoffs equal to one near the centers allow us to use
formal adjoints throughout.

For a compact test with positive limiting expectation the product
formula bounds the scaled eigenvalues, while the commutator formula
bounds their imaginary parts divided by $h$. After passage to a
subsequence, any constant multiple of the limit arising from these
imaginary parts in the
transport equation vanishes. Indeed, integration along the complete
flow gives this on comparing finite nonzero total masses. No norm
convergence at infinity is needed.

We now determine which diagonal flows the lift admits at a wall.
A symmetric Hamiltonian matrix anticommutes with the complex structure
and diagonalizes in $K$ with paired eigenvalues $\pm x_i$. The first
$g$ power sums of $x_i^2$ determine the ordered nonnegative list.
Flow velocities in the parallel frame are $2j\xi^{2j-1}$, since the
skew part of the Maurer--Cartan form gives the metric torsion-free
connection on the symmetric space. Vandermonde interpolation on the
distinct positive squares gives every diagonal logarithm constant
on each equal positive block and zero on the zero block, with opposite
entries on the partners. In particular we may take $H$ with ones on
all positive coordinates and zeros elsewhere.

Let $\xi_\infty^{\rm ord}$ denote the limiting ordered diagonal and
$K_\infty=Z_K(\xi_\infty^{\rm ord})$. For a Borel ordered diagonalizer
$k(\xi)$ we average $g_0 k(\xi)l$ over probability Haar measure on
$K_\infty$. We use this same group throughout the subsequence.
At any limiting momentum, compactness makes all limits of the
diagonalizers agree modulo $K_\infty$, even on a wall.
The average thus gives the uniform lift of the limiting cotangent
measure, invariant under the indicated diagonal flows. Before passage
to the limit its density is the squared
norm of the vector with components
\[
                (\xi,l)\longmapsto J_h(g_0 l^{-1}k(\xi)^{-1},\xi).
\]
Every left Hecke operator commutes with these right shifts. The
degree bound allows us to pass to a common subsequence on which
the eigenvalues converge at each fixed prime and type. The
multiplication laws show that the resulting Satake characters are
genuine characters and hence define the limiting polynomials of
Section~\ref{sec:exact}. We normalize any nonzero limiting frame
measure to a probability $\nu$.

\subsection{Common parts and the limiting equations}\label{sec:common}

To pass the equations to the limit we keep track of the inner
products between the different translates. Let $\Delta$ be the
countable group of normalized rational positive similitudes. The
counting lift of $\nu$ is a locally finite $\Gamma(N)$-invariant
measure on $G$, which we denote by the same symbol. We put
$\nu_r(E)=\nu(rE)$. A compact exhaustion allows us to form a
strictly positive weighted sum $\varpi$ of all $\nu_r$ that is
finite on compact sets. It is quasi-invariant under $\Delta$.

The Gram measures of the prelimit vectors at $rg_0$ and $sg_0$ have
a simultaneous vaguely convergent subsequence by local Cauchy--Schwarz.
After division by the surviving mass, their limiting diagonal entries
are $\nu_r$. The densities against $\varpi$ form positive semidefinite
matrices, as one sees by testing countably many rational complex
combinations. Completion of the formal span gives vectors $v_r(g_0)$.
If $J_d$ is the density of $\varpi(d\,\cdot)$ relative to $\varpi$, then
\[
 \begin{gathered}
 \norm{v_r}^2=\frac{\mathrm d\nu_r}{\mathrm d\varpi},\qquad
 v_{\gamma r}=v_r\quad(\gamma\in\Gamma(N)),\\
 \Gram_{r,s}(dg_0)J_d(g_0)=\Gram_{rd,sd}(g_0).
 \end{gathered}
\]
At each $r$ the prescribed Hecke sum over indices $br$ equals its
limiting eigenvalue times $v_r$. The squared residual is a finite
linear combination of Gram measures with limit zero. Thus all equations
hold simultaneously, including at zero indices. No scalar equation
for $T$ is necessary.

The covariance identity gives an isometry taking $v_r(dg_0)$ to
$v_{rd}(g_0)/\sqrt{J_d(g_0)}$. For pullback we multiply the transported
section by $\sqrt{J_d(g_0)}$, so its squared norm over a set equals
the original squared norm over the translated set. Gram--Schmidt
in a fixed enumeration gives measurable bases. We integrate equivariant
sections over a fundamental set. In particular $v_1$ is a unit
section downstairs. These are precisely the fiber isometry and
density in the incidence lemma of Section~\ref{sec:model}.
Reversal on marked covers therefore gives the transpose with the
same weights and the stated row and column bounds for cutoffs.

We shall need to condition on certain data without losing the
equations. We call a label on $X_N$ shared if its values at
$\Gamma(N)rg_0$ and
$\Gamma(N)sg_0$ agree wherever both corresponding squared norms are
positive, almost surely for each pair. Equivalently it agrees on
common parts of the two counting lifts to finite rational correspondence
covers.

Conditioning on such a label preserves the equations. Indeed, at
each base point we may take the label of the first positive index.
Covariance makes the choice invariant under reindexing by $\Delta$.
We disintegrate the Gram measures over that label with the downstairs
probability law, using a countable exhaustion or a summable reference
measure in the locally finite case. Countable tests preserve
positivity, covariance
and zero residuals. Uniqueness identifies diagonal conditionals with
translates of counting lifts of conditional probabilities. Repeating
the density construction proves the assertion. It gives no such
conclusion for arbitrary ergodic components.

The exact marks we need are insensitive to scalar multiplication of
the frame. For a fixed real subspace $E$ or a fixed projector $P$,
respectively, we put
\[
 A(g)=gE \qquad\text{or}\qquad A(g)=gPg^{-1}.
\]
For a Lie subalgebra $E$ the subspace action is $A(g)=\Ad(g)E$
on the endomorphism space. If $r=\lambda B\in\Delta$ with
$B\in\GL_6(\Q)$, then $A(rg)=B A(g)$ in the first case and
$A(rg)=B A(g) B^{-1}$ in the second, with $\Ad(B)A(g)$ for
a Lie subalgebra. In each case rationality holds at $rg$ if and
only if it holds at $g$, since $B^{-1}$ is
rational too. This uses scalar invariance. For example,
$r=\diag(pI_3,I_3)/\sqrt p$ fixes the real line $\R e_1$ defined
over $\Q$, although $re_1=\sqrt p\,e_1$ is irrational.
No such rationality assertion is made for tensors of nonzero scalar
weight. The indicator of rationality descends to $X_N$ and is
shared. If the event has positive mass we may therefore condition
on it and normalize as above.

We denote the corresponding action on rational sheets by $b\cdot M$.
For this conditional probability we set
\[
 v_{r,M}(g)=\one_{\{M=A(rg)\}}v_r(g).
\]
At sheet $M$ over $rg$ the summand indexed by $br$ is pulled back
from sheet $b\cdot M$. Its indicator is
$\one_{\{b\cdot M=A(brg)\}}=\one_{\{M=A(rg)\}}$.
For a list of weights $c_b$ and eigenvalue $a$, in common fiber
coordinates this gives
\[
 \sum_b c_b v_{br,b\cdot M}(g)
  =\one_{\{M=A(rg)\}}\sum_b c_b v_{br}(g)=a v_{r,M}(g).
\]
Even when $v_r(g)=0$, the middle sum vanishes by the equation at
that index. The same equivariance handles changes of level
representative. Each positive index has exactly one rational mark,
so $\sum_M\norm{v_{r,M}(g)}^2=\norm{v_r(g)}^2$ and the integrated
norm remains one. This is the desired compatible section. The
transport identity depends on marking the image of a fixed object.
Choosing a short rational line separately in each lattice would
give no such identity.

\section{\texorpdfstring{T\kern0.06em w}{Tw}o finite amplifiers}\label{sec:amplify}

To bound the mass of a set by counting Hecke returns, we shall
need an operator with eigenvalue bounded away from zero. In some
counts the shape of its type will matter as well. The next two
alternatives hold for large good primes and arbitrary Satake
parameters. A row is a type $(j,0,\ldots,0)$ with $j>0$. We omit
trailing zeros in types.

\begin{lemma}[Row alternative]\label{lem:row}
Some $C(j)$ with $1\le j\le2g$ has eigenvalue of absolute value at
least $c_g>0$.
\end{lemma}
\begin{proof}
If the assertion fails, all these values tend to zero along a
sequence with $p\to\infty$. We put $y_i=z_i+z_i^{-1}$. The
transform of $C(j)$ has weighted degree at
most $j$ in the elementary symmetric functions of the $y_i$, with
the $l$th assigned degree $l$, by expanding orbit sums of total
exponent at most $j$. As $p\to\infty$ these transforms converge
coefficientwise to the characters of traceless symmetric tensors of
the standard odd orthogonal representation. Taking symmetric tensors
and subtracting the trace summand two degrees earlier gives generating
series
\[
                       \frac{1+X}{\prod_i(1-y_iX+X^2)} .
\]
In degree $j\le g$ the coefficient of the $j$th elementary function
is $(-1)^{j+1}$, with other terms involving only earlier ones.
Thus the first $g$ equations bound all elementary functions inductively
even for initially unbounded parameters. Passing to a limit, we
see that vanishing through degree $2g$ would force the denominator
to equal $1+X$ through degree $2g$. This contradicts its leading
coefficient being one.
\end{proof}

\begin{lemma}[Non-row alternative]\label{lem:nonrow}
For $g\ge2$ some non-row $C(\mu)$ with at least two positive entries
and sum of entries at most four has eigenvalue of absolute value at
least $c'_g>0$.
\end{lemma}
\begin{proof}
We first isolate the contribution of rows to the products
$ZC(j,1)$, $j=1,2$. The only possible row is $(j)$, and its
coefficient is bounded away from zero. To see the restriction on
the type, we reverse the last neighbor at a row lattice $R$ of
type $(k)$ relative to $L$. Its image modulo $L$ is cyclic of
order $p^k$. The neighbor $S$ of type $(j,1)$ has noncyclic image of
order $p^{j+1}$. Their intersection $U$ has index $p$ in both. Its
image is cyclic of index $p$ in the image of $S$. If smaller than
the image of $R$, then $U\cap L=R\cap L$ by the index formula.
Consequently $S$ contains $R\cap L$ and its image lies in the cyclic
annihilator $(R\cap L)^\sharp/L$, impossible. Hence the intersection
has full image of order $p^k$ and $k=j$. The zero type is impossible
as well.

By Satake the row coefficient tends to a positive integer. Indeed
the tensor product of the standard representation and its traceless
symmetric $j$th tensor contains highest weight $(j,1)$ by the vector
tensor rule. In the symmetric tensor convention the first two
isotropic basis vectors $u,v$ give the highest weight vector
\[
                   v\otimes u^j-u\otimes(vu^{j-1}).
\]
This is traceless in the last $j$ slots and killed by the raising
operators. Self-duality reverses the tensor multiplicity.

Now suppose that all the indicated non-row values tend to zero.
Moving the unique row term of $ZC(1,1)$ to the left, we see from
the vanishing in the limit of the $C(1,1)$ value that the $Z$ value
also tends to zero. Next $ZC(2,1)$ forces the $C(2)$
value to tend to zero. Yet $Z^2$ has only the zero type and types of
sum at most two, and its constant coefficient is $p^{-2g}$ times the
$Z$ degree, tending to one. This contradiction proves the claim.
The support bound on total sum follows by multiplying intersection
indices.
\end{proof}

Two row steps have terminal type of length at most two, meaning at
most two nonzero entries. Using the sum of the three lattices shows
that the image of the terminal lattice modulo the starting one lies
in an extension of a cyclic group by a cyclic group. At distinct
primes the local types are independent and primary decomposition gives
one intermediate for a specified endpoint. At a repeated prime each
endpoint of type $\mu$ in a fixed product has weight at most
$Cp^{-\rho\cdot\mu}$ by Section~\ref{sec:level}.

For either alternative we take one sum at each of $L$ primes,
with signs matching the real eigenvalues. For a Borel set $E$ let $R(E)$ bound
from each point in $E$ the total absolute product weight of two-step
paths returning to $E$ using these sums. With $c$ the corresponding
lower bound we have
\begin{equation}\label{eq:return}
                         \nu(E)\le \frac{R(E)}{(cL)^2}.
\end{equation}
Indeed, the pairing of the signed sum applied to the unit section
cut to $E$ with the full section has absolute value at least
$cL\nu(E)$. On expanding the squared norm of the image, we bound
each paired product by half the sum of the squared norms and reverse
paths. The result is at most $R(E)\nu(E)$. This argument requires
no absolute continuity relative to Haar measure.

\section{Counting returns to subgroups and flags}\label{sec:returns}

The return estimate is useful when the returning elements belong
to a subgroup whose local orbits are small enough. For a fixed
reductive $\Q$-subgroup $H'$ of $\Sp$, possibly disconnected,
the number of distinct local lattice endpoints of ambient type
$\mu$ from $H'(\Q_p)$ is bounded, outside finitely many primes, by
\begin{equation}\label{eq:count}
        C_\mu\max_t p^{b(t)},\qquad
        b(t)=\sum_{l>0} l\,\dim\Lie(H')_l .
\end{equation}
Here $t$ ranges over cocharacters of the connected group over an
algebraic closure, with paired weights on the standard representation
equal up to ordering to $\pm\mu$. The subscript $l$ denotes a
$t$-weight. If there is no such type the count is zero.

Indeed, we may spread out the subgroup, its faithful inclusion and
the component scheme over the integers with finitely many primes
inverted. The connected group is unramified elsewhere with hyperspecial integral
points. A component having local points has an integral representative
by Lang's theorem on the special fiber~\cite{Lang} and smooth lifting.
We apply the unramified Cartan decomposition to the identity
component~\cite{BT,Mac}. A geometric maximal torus splits over an unramified
extension, and the representation weights give ambient elementary
divisors since the integral torus weight spaces split there.
Faithfulness bounds the number of candidate cocharacters at fixed type.

For each candidate the number of right integral cosets is bounded
by the hyperspecial index $O(p^{b(t)})$. At the first digit the
parabolic flag variety contributes $O(p^r)$ for $r$ positive weight
dimensions. The successive congruence layers contribute
$p^{\sum_{l>0}(l-1)\dim\Lie(H')_l}$. This Cartan index formula also
applies to Frobenius-permuted roots, with dimensions counted over
the base field. The integral model's compact subgroup maps into the
ambient compact subgroup, so these counts suffice. The same bounds
hold for inverse representatives.

In the application the subgroup will vary with the returns, so we
must control the exceptional primes. For varying skew matrices in
the symplectic Lie algebra we take the centralizers of their
semisimple parts. For an integral matrix of size $B\ge2$ the
semisimple part is a rational polynomial in the matrix. One can
solve for the square-free reduction on generalized eigenspaces,
or iterate $X\mapsto X-f(X)/f'(X)$ in the characteristic algebra,
where $f$ is the square-free part of the characteristic polynomial.
The error squares at each step. In bounded dimension boundedly many
rational operations give heights at most $CB^C$. Opposite generalized
eigenspaces pair with each other and no others, proving skewness of
the semisimple part.

We exclude the primes dividing $2$, the denominators, the discriminant
of the square-free polynomial and its nonzero constant term after
removing zero roots and clearing denominators. The product of these
integers is at most $CB^C$. At each
remaining prime the distinct spectral projections split integrally
over an unramified extension by interpolation. The pairing is perfect
between opposite factors and on the kernel. This gives smooth reductive
integral centralizers by unramified descent from split block models.
Possible root data and types are bounded in terms of $g,\mu$ alone,
so~\eqref{eq:count} is uniform. Commuting with the original matrix
implies commuting with its semisimple part.

If the kernel has dimension $2z$ and nonzero opposite pairs have
multiplicities $m_i$, the split centralizer is
$\Sp_{2z}\times\prod_i\GL_{m_i}$, where $z+\sum_i m_i=g$. Ordering
weights within factors and using rearrangement bounds the positive
weight sum by the dot product of $\mu$ with the decreasing rearrangement
of the combined lists
\[
   2z,2z-2,\ldots,2,\qquad
   |m-1|,|m-3|,\ldots,|1-m|\quad\text{for each }m=m_i .
\]
If $2z\le g$ this sorted list is termwise at most $\rho$. For an
integer $j\ge1$, a $\GL$ block of size $m\ge j+1$ has at most
$m-j+1$ entries at least $j$, and smaller blocks have none. Any
contributing $\GL$ block already discards at least $j-1$ entries
in the combined list. Otherwise the $\Sp$ list alone has at most
$g-j+1$ entries at least $j$ for $j\le g$, since its maximum is at
most $g$ and its entries are distinct. For $j>g$ the count is zero.

The dot product inequality is strict when $\mu$ has at least two
positive entries. The first entry is less than $g$ unless $2z=g$,
when the second is at most $g-2$. In the strict case the exponent
saving is at least one.

\subsection{Recurrent flags}\label{sec:flags}

We apply the strict inequality to returns that almost preserve a
flag. Let $H$ be diagonal with $k$ ones, $g-k$ zeros and opposite
entries on the partners, or a signed permutation, with $k\ge g/2$,
$k>0$. We write $a_t=\exp(tH)$ and let $E_H$ be the top eigenspace.
The distance between flags is the distance between their orthogonal
projections.

\begin{lemma}\label{lem:flags}
Fix a bounded set of lifts with bounded inverses. Suppose a center
$g_0$ in this set satisfies, at a large integer $n$,
\[
                 \ell(\Gamma(N)g_0a_{n/4})\ge\exp(-\beta n).
\]
For sufficiently small fixed $\beta>0$, the set of lifts $g'$ there
with $g'E_H$ within $C\exp(-n)$ of $g_0E_H$ has mass at most
$C'\exp(-\alpha n)$ for some $\alpha>0$ under any probability with
the lifted equations. The constants may depend on the bounded set,
rank and level.
\end{lemma}

\begin{proof}
It suffices to work in one injective chart, since we can sum over
boundedly many such charts. Our aim is to put all the relevant
returns in a single centralizer before choosing the primes for
the amplifier. For $P=\exp(\gamma n)$ with $\gamma>0$ small, we
consider every two-step return with any non-row candidates of
Section~\ref{sec:amplify} at primes at most $P$. In these lifts the
rational matrices, after
clearing a scalar denominator, are integral of size at most $CP^C$,
as are the corresponding cleared inverses. Each return sends one
nearby plane exactly to another. Thus its blocks from the top to
lower weights in the $g_0$ frame are $O(P^C\exp(-n))$, as is the
middle-to-bottom block by the inverse relation and symplectic
adjunction. In the frame $g_0a_{n/4}$ all off-weight blocks are
$O(P^C\exp(-n/4))$. The adverse ones grow by at most $\exp(n/2)$,
while the others contract by at least $\exp(-n/4)$.

By Section~\ref{sec:gaps} we may reduce to $g'=\gamma_0g_0a_{n/4}$
with norm and inverse norm at most $C\exp(C\beta n)$, where $\gamma_0$
is integral in the level group. The integral conjugates have size at
most $C\exp(C(\gamma+\beta)n)$ and their commutators with
$g'H(g')^{-1}$ are $O(\exp(-n/4+C(\gamma+\beta)n))$.
We solve the simultaneous linear commutant equations in integral
symplectic Lie coordinates. An invertible pivot minor on independent
rows has absolute value at least one. Its cofactors therefore bound
the correction from the real approximate solution to an exact
one by $C\exp(-n/4+C'(\gamma+\beta)n)$ independently of the number
of rows.

For $\beta,\gamma$ sufficiently small the coefficient of degree
$2g-2k$ of the characteristic polynomial remains nonzero after the
correction, since it is $\pm1$ beforehand and its derivatives grow
polynomially.
Clearing the pivot determinant gives an integral basis over $\Q$ for
the nullspace of size at most $C\exp(C'(\gamma+\beta)n)$. Polynomial
interpolation gives a combination with coefficients in
$\{0,\ldots,2g\}$ retaining the nonvanishing. Conjugating back gives
a single integral skew $D$ of size at most $C\exp(Cn)$ commuting
with all cleared returns. Its semisimple part has kernel dimension
at most $2g-2k$. Requiring only nonzero trace of the square would be
insufficient in general rank.

The excluded integer for $D$ removes $O(1)$ primes from $[\sqrt P,P]$.
We apply Lemma~\ref{lem:nonrow} on the rest. For distinct primes $p,p'$,
\eqref{eq:count} and the strict saving bound the total return weight
per ordered pair by $C/(pp')$. For equal primes every terminal type
contributes $O(1)$ by the weak inequality and Section~\ref{sec:amplify},
including type zero. Local endpoints bound global endpoint multiplicity
by primary decomposition and the congruence coset convention.
Equation~\eqref{eq:return} gives $O(1/L+1/P)$ as required.
\end{proof}

For an invariant probability the center condition holds eventually
almost surely without a moment assumption. Along integer iterates of
$a_{1/4}$ almost every point returns with positive limiting frequency
to some compact set, by the pointwise ergodic theorem on an increasing
compact exhaustion. The gap since the last visit is $o(n)$, and the
logarithm of the shortest length changes by a bounded amount per step.
This gives the required sublinear bound.

\section{\texorpdfstring{F\kern0.06em r}{Fr}om flag decay to unipotent invariance}\label{sec:leaves}

We now relate the decay of flag neighborhoods to symmetries of
conditional measures on expanding leaves. Let $T_0x=xa_1$ and let
$U$ be the group expanded by
$\delta_tu=a_t^{-1}ua_t$. Its Lie algebra consists of the strictly
expanding blocks, with weights $1,2$ omitting any absent space, and is
at most two-step nilpotent. The opposite parabolic to $U$ stabilizes
$E_H$. Only the lower entropy bound below uses
Lemma~\ref{lem:flags}. Section~\ref{sec:last} gives the substitute
for $k=1$. We work with an invariant probability, allowing the
normalization of any nonzero vague limit.

We first describe the projective leaf measure $\Phi$ on $U$,
centered at the point. In countably many relatively compact product
boxes $s(z)u$ we disintegrate the restriction over $z$, retaining
points in the support of the plaque conditional, as we may almost
surely. We include all integer time translates of the boxes. On an overlap,
for a given transition branch, the transverse change depends only
on $z$ and the plaque change is left translation. Uniqueness of
disintegration gives proportional restrictions. By considering
finite unions of relatively compact coordinate balls on the same
branch we obtain a common scalar even across gaps in the support.

At negative returns to smaller interiors of a fixed box, forward
translation gives arbitrarily large centered plaque balls since
inverse dilation contracts compact sets. On the recurrent set a
point has trivial stabilizer in $U$, since a nonidentity element
would contract into the injectivity neighborhood at these returns.
Exhausting $U$ by the translated plaque balls gives a measurable
projective Radon measure $\Phi(x)$ with the identity in its support.
Countable charts and determining tests suffice. For conull local
plaque points we have the following equalities of projective classes
on the whole group, with $L_w$ left translation,
\[
          \Phi(xw)=(L_{w^{-1}})_*\Phi(x),\qquad
          \Phi(T_0x)=(\delta_1)_*\Phi(x).
\]
For representatives of mass one on the open unit ball, each
pushforward on the right is divided by its mass on that ball.
For the first identity the large translated boxes for $x$ contain
$xw$ with arbitrarily large margin. The second holds also at each
fixed real time by including the corresponding translates.

A bounded invariant function is constant along almost all conditional
plaques. To see this, we couple two samples over the same transverse
coordinate in a box. Both marginals are dominated by the invariant
probability up to a fixed factor. We may therefore approximate the
function in $L^1$ by compactly supported continuous functions and
compare their values at negative times, when the two points approach
one another. This proves equality and applies simultaneously to
countably many tests of a label.

On a rational correspondence cover both lifted probabilities are
invariant. Their densities relative to their sum are invariant and
therefore plaque-constant for the sum. Their leaf measures agree with
those of the sum wherever the respective density is positive, first
locally and then on the expanding exhaustion. They also pull back
from the endpoints by evenly covered boxes. Thus $\Phi$ is shared,
although it need not be time invariant.

The symmetry of interest is the closed group $J$ of left translations
preserving $\Phi$ up to scalar. We denote its Lie algebra by $V$.
Both are measurable by testing
proportionality on a countable dense set of compact tests and testing
intersection with compact coordinate balls by minimization.
Covariance and recurrence give $\delta_t V=V$ for every $t$ almost
surely, using the induced action on the Lie algebra. A recurrent
exterior line for a real positive diagonal action has a single weight
by domination of the largest weight.

Almost surely $J=\exp V$. Otherwise by the closed subgroup theorem
the infimum of the homogeneous radius on $J\setminus\exp V$ is positive
finite, and is multiplied by $\et$ under $\delta_1$, incompatible
with a stationary distribution. Here the homogeneous radius is the
maximum of the first-layer norm and the square root of the second-layer
norm. The logarithm of
the scalar character on $\exp V$ is a linear functional contracting
under this transport. Its stationary law likewise forces zero.
Thus $V$ is shared and invariant and its group preserves the leaf
measures exactly.

To pass from this left invariance of the leaf measures to right
invariance on the quotient, we use the constancy of $V$ on conditional
plaques. By the whole-group formula almost every displacement $w$
of their support normalizes $V$,
also on the expanding exhaustion. In centered coordinates the measure
is supported on this normalizer and invariant on the left by $\exp V$.
It is also right invariant by $\exp V$ there. Indeed, local
disintegration along left cosets of this normal subgroup gives
Haar measures by left invariance. Conjugation by a normalizing
element of $U$ has determinant
one on $V$ by unipotence, so right translations preserve those same
measures.

Equivalently conditional integrals of right derivatives of compactly
supported plaque tests vanish. A partition of unity and integration
along a flow give global invariance after conditioning on $V$. The
same argument on disintegrating over the invariant sigma algebra gives
$\exp V$ invariance of almost every time component with this label,
since invariant labels are plaque-constant. The argument uses Hecke
equations only where sharing has been established.

\subsection{Nonvanishing of the symmetry algebra}\label{sec:entropy}

If $V=0$ on a set of positive measure, sharing allows us to restrict
to this set and normalize. The leaf conditionals persist since the
label is invariant. Now $J$ is trivial, so $\Phi$ identifies the
point along each local plaque of a conull set. We shall see that
this forces the entropy of return names conditional on the leaf
measure to grow sublinearly.

Working with returns avoids any integrability hypothesis on
$\log\ell$. Let $B$ be a compact set of positive mass and $S$ the
first return to $B$ under $T_0$, with return time $r$. The induced map
preserves $\nu_B=\nu|_B/\nu(B)$ and $r$ is
integrable by the disjoint return tower bound. In a fixed finite
atlas of bounded frame charts let $d=\dim_{\R}G=21$. For $A>2$,
larger than every expanding weight, we partition $B$ first by $r$
and then into pieces of diameter at most $c\exp(-Ar)$ in these
charts. Here $c$ is small enough for the uniform injectivity radius
on $B$. A chart grid requires at most $C_1\exp(dAr)$ pieces in total for each
duration. Thus the resulting partition satisfies
\[
 H_{\nu_B}(\calP)
 \le H_{\nu_B}(r)+\log C_1+dA\,\mathbb E_{\nu_B}r<\infty ,
\]
since a positive integer of finite mean has finite entropy (compare
with a geometric law). For two points with the same labels
at successive returns their small logarithmic displacement at the
next return is $\Ad(a_r^{-1})$ applied to the current one. Indeed the
propagated displacement is within the uniform injectivity radius on
the compact return set by the diameter choice. This requires no
intermediate chart in the cusp.

With $\calP_0^n$ denoting the names through $n$ returns, our claim
under $\nu_B$ is
\[
                         H(\calP_0^n\mid\Phi)=o(n).
\]
Within a current atom the transverse coordinate $z$ and $\Phi$
determine the point almost surely. Indeed, on the common conull set
of plaque identities in the countably many boxes, two points with
the same $z,\Phi$ differ by an element of the trivial
group $J$. Thus the conditional law given the atom and these two
coordinates is a point mass. For $\eta>0$ we can thus find finite grids $Q$ in
$z$ on finitely many atoms, constant elsewhere, such that
\[
    H(\text{next label}\mid\text{current label},\Phi,Q)<\eta .
\]
For this we use increasing grids with null boundaries for the
restricted transverse laws, convergence of conditional expectations
and finite entropy to truncate the next label.

It remains to estimate the information needed to specify the grid
at later returns. Let $\mathcal R$ be a finite-entropy initial
refinement of $\calP$ of diameter at most $\varepsilon$ in local
lifts. Two points with this
initial label and a common prefix through $j$ have displacement at
step $j$ equal to the initial displacement conjugated by the elapsed
time. Outside $\Lie(U)$ all components are $O(\varepsilon)$ since they
do not expand. Total displacement stays in a fixed small coordinate
ball. In the finitely many charts for $Q$, transverse distance is
therefore $O_Q(\varepsilon)$, by deleting expanding components and
using smoothness of the local quotient by $U$ on a larger chart.
The $Q$-label at $j$ is predictable from $\mathcal R$ and the prefix
except within $O_Q(\varepsilon)$ of grid boundaries. By stationarity
its error probability tends to zero uniformly in $j$. Its conditional
entropy is at most $\eta$ for small $\varepsilon$, by binary error
entropy plus error probability times the logarithm of the alphabet size.
Finally $\Phi$ at step $j$ is determined by initial $\Phi$ \emph{and
the prefix}, since the prefix records all elapsed times. The chain
rule gives $H(\mathcal R)+H(\calP)+2n\eta$ as an upper bound, proving
the claim.

On the other hand, a name through $n$ returns has initial expanding
displacement $O(\exp(-n))$, since elapsed time is at least $n$ and final
displacement is bounded. Deleting the expanding part gives an element
of the Lie algebra of the flag stabilizer. Thus the whole name is
within flag distance $C\exp(-n)$ of each of its centers in the chart.
For $k\ge g/2$, Section~\ref{sec:flags} gives a positive-measure
subset of $B$ satisfying the center condition for all large $n$ with
a common start.

The conditional probabilities $\nu_\phi$ given $\Phi$ on the original
space satisfy the lifted equations. By Lemma~\ref{lem:flags} a name
meeting these centers has $\nu_\phi$-mass at most $C\exp(-\alpha n)$.
Conditioning also on $B$ divides this bound by $\nu_\phi(B)$.
By disintegration we can restrict the centers to
$\nu_{\Phi}(B)\ge\varepsilon_0$ for some fixed $\varepsilon_0>0$
and still retain positive measure. Integrating the negative logarithm
of the conditional name mass now gives a positive linear lower
bound, a contradiction.
Reversing time gives both signs, though one suffices below.

\section{The algebraic reduction}\label{sec:algebra}

\subsection{A shared algebra and a rational envelope}\label{sec:envelope}

We now explain how a nontrivial unipotent symmetry restricts a
non-Haar component. We shall use this reduction for the one-pair
direction only after establishing symmetry in that case.

Let $D_0=\{a_t:t\in\R\}$. For a $D_0$-ergodic probability $\eta$ let
$\fh(\eta)$ be the Lie algebra of its stabilizer under right
translations. This is measurable by testing rational times and a
countable dense set of compact tests.

To retain the Hecke equations after conditioning, we first show
that the field $\fh$ of component algebras is shared. Over a
$D_0$-ergodic probability the counting lift on a finite correspondence cover has
finitely many components because every invariant set has almost surely
constant fiber cardinality. Each component projects to the given
probability. The downstairs stabilizer algebra is $D_0$-graded.
Its zero-weight flows preserve the lifted probability and commute
with $D_0$, so preserve the finitely many pieces by connectedness and
strong continuity. Nonzero weight flows preserve the pieces by
contraction. Indeed in the unitary representation of the lifted
stabilizer a $D_0$-invariant indicator is fixed by a flow contracted
along a sequence in $D_0$, by strong continuity. The converse follows
by projection. Thus on either counting lift the component algebra
agrees with that at the corresponding endpoint. On the common part,
pointwise ergodic averages give the same component. This proves sharing.
The nonzero expanding invariance of Section~\ref{sec:leaves} applies
to continuous-time components too, by plaque constancy of their labels
or decomposition of time-one components.

Conditioning on $\fh$ therefore gives a probability which retains
the equations and is an integral of time components with this fixed
algebra. If $\fh$ is the full Lie algebra, the components are Haar.
Otherwise let $\fn$ be the Lie algebra generated by all nilpotent
matrices in $\fh$, and $U'$ the connected analytic group generated by
their one-parameter groups. It is nontrivial by the expanding
invariance, using Section~\ref{sec:last} in the one-pair case.
Nilpotence is conjugation invariant, so $D_0$ and the connected
stabilizer normalize $U'$.

For a $D_0$-ergodic $\eta$ with algebra $\fh$, almost every
$U'$-component $\theta$ has stabilizer algebra contained in $\fh$.
Indeed equivariance of disintegration makes the law of $\fh(\theta)$
stationary under $\Ad(D_0)$. Subspace recurrence forces
$\Ad(D_0)$-stability as in Section~\ref{sec:leaves}. This label is
then time invariant, hence constant by ergodicity of $\eta$. Its
flows preserve the integral $\eta$, proving the containment. No
Hecke invariance for $\theta$ enters here. One can use the invariant
sigma algebra of a countable dense subgroup and strong continuity
for these decompositions.

We can now apply Ratner's measure classification~\cite{Ratner} in the form
of \cite[PDF p.~525]{LICM} and
\href{https://people.math.osu.edu/shah.595/polynom.pdf\#page=11}{Shah,
Theorem~4.2, pp.~720--721}. Here $G$ is connected, $\Gamma(N)$
is a lattice by~\cite{BHC}, and $\theta$ is a $U'$-ergodic probability.
The nontrivial group $U'$ is generated by one-parameter subgroups
of exponentials of nilpotent matrices, hence by Ad-unipotent flows.
It follows that $\theta$ is homogeneous on a closed finite-volume
orbit of a closed group containing $U'$. Its
connected stabilizer has Lie algebra inside $\fh$, so normalizes $\fn$.
The measure is carried by one orbit of the identity component as
well, by $U'$-ergodicity and countability of components. Hence it
lies on a single orbit of the algebraic normalizer of $\fn$.

We denote this normalizer by $N(\fn)$. The point is to obtain a
rational group without assuming that $N(\fn)$ itself is rational.
On such an orbit we write the original point as $\Gamma(N)g_1$,
put $L'=g_1N(\fn)g_1^{-1}$ and
$\Lambda'=\Gamma(N)\cap L'$. Points are represented by $b$ in
$\Lambda'\backslash L'$ via $\Gamma(N)bg_1$. Compact exhaustion
makes the orbit model and its inverse Borel.

For each $m$ the space of polynomials in matrix entries of degree
at most $m$ vanishing on $\Lambda'$ is rational by integer
evaluation. The polynomials vanishing on $\Lambda'b$ form a continuous
subspace-valued function on the orbit model. Under right action of a
conjugated unipotent generator it follows a unipotent linear action on
polynomials. Almost surely the subspace is recurrent and hence fixed
along the entire one-parameter group. Indeed the orbit of an exterior
line is polynomial with fixed leading line, so recurrence forces the
original line to be fixed. This holds simultaneously for all $m$
and finitely many generating directions. Translating back and evaluating at the
identity shows that $bg_1U'g_1^{-1}b^{-1}$ lies in the rational
Zariski closure of $\Lambda'$, inside $L'$.

For almost every frame $g_0$ the smallest $\Q$-algebraic subgroup
containing $g_0U'g_0^{-1}$ is therefore nontrivial and contained in
$g_0N(\fn)g_0^{-1}$. It exists by intersection and Noetherianity.
Its identity component is rational and contains the connected
generating groups, so the envelope is connected. It is proper since
$\fn$ is nonzero and proper and the ambient Lie algebra is simple.

Transporting this rational envelope back by $g_0^{-1}$ gives a
measurable shared label. Rational algebraic subgroups form a countable
family and containment of the generating flows can be tested at
rational times. Conjugation by a rational similitude is a
$\Q$-automorphism transporting the minimal envelope exactly. The
transported Lie algebra suffices as label by connectedness.

After conditioning on this label we have a fixed nontrivial proper
connected real algebraic group $L$, or its complexified Lie algebra,
taken to a rational one almost surely. The probability still satisfies
the equations.
If the rational group has a nontrivial unipotent radical, let $W$ be
its fixed vectors. This is a nonzero rational space by triangularization.
The radical $W\cap W^\perp$ for the alternating form is nonzero.
Otherwise $W$ would be nondegenerate and its nonzero invariant
perpendicular would have a fixed vector too, or the whole action would
be trivial. Taking fixed vectors and the alternating radical commutes
with conjugation. Pullback therefore gives a fixed nonzero real
isotropic subspace rational after frame transport. The construction
in Section~\ref{sec:common} would give a compatible unit section,
contrary to Proposition~\ref{prop:tight}.

\subsection{A test with two moving pairs}\label{sec:transvection}

We are left with the case in which $L$ is reductive. On a
positive-mass set of local lifts the
transported rational Lie algebra has one fixed value $\mathfrak l_0$,
by countability. All returns between those lifts normalize
$\mathfrak l_0$. Its algebraic normalizer $H'$ in $\Sp$ over $\Q$
is proper and reductive. In characteristic zero the connected
normalizer acts by inner automorphisms on the semisimple derived
algebra and trivially on the central torus. It is the product of the
derived group and the connected centralizer. The latter is reductive
by complete reducibility, or by decomposing into isotypic summands
and their duals. Properness follows from simplicity.

An infinitesimal transvection over $\C$ is the map
$v\mapsto\langle w,v\rangle w$ for $w\ne0$, with the symplectic
pairing. Suppose $\Lie(H')$ has no such element. For a cocharacter
with at most two moving pairs of magnitudes $a\ge b\ge0$, $a>0$, we
claim
\begin{equation}\label{eq:small}
             b(t)<ga+(g-1)b ,
\end{equation}
where $b(t)$ is the positive weight sum in~\eqref{eq:count}.

Via the pairing we identify the symplectic algebra with symmetric
two-tensors. For $a>b$, write $u$ for the highest vector and $V_0$ for
the complement of its symplectic pair. Positive vectors have components
only in $u^2$, $uV_0$ and $\Sym^2V_0$. There is no $u^2$ since
weight $2a$ occurs only there. Under projection of the positive
subalgebra to $uV_0$ the image directions in $V_0$ are isotropic,
since the $u^2$ component of their bracket is a nonzero constant times the pairing
with no other contribution. Thus the image has dimension at most
$g-1$. Its weights sum to at most $(g-1)a+b$ since at most one
direction has weight $a+b$. In the kernel the only possible positive
weights are $2b$ and $b$ when $b>0$. The former is excluded by the
same transvection criterion in the kernel. The remaining directions
are isotropic in dimension $2g-4$ by bracketing, so the kernel
contributes at most $(g-2)b$. For $b=0$ it contributes zero.
This proves strictness even if individual weights of the two parts
coincide.

For $a=b>0$ let $E$ be the top two-plane. The weight-$2a$ part is a
subspace of $\Sym^2E$ avoiding nonzero rank-one tensors. It has
dimension at most one since any complex pencil of binary symmetric
matrices meets the determinant cone. If present it is spanned by a
nonsingular matrix. There is a nonsingular symmetric form on $E$
annihilating that part by contraction, as one sees by diagonalizing
the spanning matrix when the part is nonzero. On the weight-$a$
part in $E\otimes V_0$, now with
$\dim V_0=2g-4$, the bracket contracted against this form is a
nonzero multiple of its tensor product with the symplectic pairing.
Thus the part is isotropic for this alternating form and has dimension
at most $2g-4$. The sum is at most $(2g-2)a<(2g-1)a$, proving
\eqref{eq:small}.

By~\eqref{eq:count} and Lemma~\ref{lem:row}, the total weight per
pair of distinct large primes $p,p'$ returning to the fixed set is $O(1/(pp'))$.
For equal primes it is $O(1)$ since only types of length at most two
occur. All returns lie in the same rational $H'$, so the finite
exceptional set of primes is fixed. Equation~\eqref{eq:return}
contradicts positive mass. The normalizer algebra must therefore
contain a complex transvection.

\subsection{Recovering a symplectic block}\label{sec:block}

The transvections determine a collection of symplectic subspaces
intrinsic to the normalizer algebra. We form a graph on the complex
directions $w$ with $w^2$ in the algebra, joining two whenever their
symplectic pairing is nonzero. The span of all these directions is
nondegenerate. Indeed, we may decompose the standard representation
under the connected reductive normalizer into irreducible invariant
summands. A rank-one map in its Lie algebra
preserves each summand and acts nontrivially on just one. Its image
direction belongs to that summand and is perpendicular to the others.
The directions in a contributing summand span it by invariance under
the connected group and irreducibility. Thus each such summand is
nondegenerate and perpendicular to the rest.

The graph components have mutually perpendicular spans, therefore
nondegenerate as well. There are only finitely many since the spans
are in direct sum. All symmetric tensors in each component span belong
to the algebra. For a nonorthogonal pair this follows by taking
the bracket and linear combinations of squares. When a new direction
pairs nontrivially with the existing span, we bracket its square
against squares in that span with nonzero pairing. Their directions
span the existing space, so induction along finite paths proves
the assertion.

On the rational side the unordered collection is rational by invariance
under all field automorphisms over $\Q$. On the fixed real side it
is intrinsic. In a Pl\"ucker chart the ratios for an individually
fixed subspace belong to $\Q$ by the fixed-field characterization.
If the total span is proper it gives a nonzero proper rational
nondegenerate space. A single span equal to the full space would
force the whole symplectic algebra.

In degree three, for half-dimensions $2+1$ the unique
plane is rational. For $1+1+1$ the identity component preserves each
plane, so its positive weight sum for types $(a,b)$ is at most
$2(a+b)<3a+2b$ for $a>0$. The row argument again excludes the fixed
set. In every surviving case a symplectic plane, taking the perpendicular
if necessary, is fixed on the real side and rational after transport.
Uniquely specified objects on the real side are real by conjugation.
We next exclude precisely this event.

\section{A symplectic plane and split vertices}\label{sec:plane}

We shall now exclude the symplectic plane directly from the lifted
equations, without invoking the preceding reduction. This will be
important in the one-pair case.

Suppose that a fixed real symplectic plane becomes rational under
frame transport on a set of positive mass. Equivalently, the
transported projector onto the plane along its alternating
perpendicular is rational there. Indeed a rational plane has rational
perpendicular, and a rational projector has rational image.
Conditioning once on this shared event gives the marked unit section
$v$ of Section~\ref{sec:common} for the projector. For each $p$ let
$\Pi$ retain the marks with projector integral at $p$. Then
\begin{equation}\label{eq:integral}
              w=\Pi v,\qquad \norm w\longrightarrow1,\qquad
              \norm{v-w}\longrightarrow0 .
\end{equation}
Each rational projector has finitely many prime denominators, so
dominated convergence applies. This gives no rate and uses a single
fixed measure at all the primes.

At such a vertex the self-dual lattice splits as the orthogonal sum
on the four-space and the plane. Conversely a split self-dual lattice
is integral for the projector and its summands are self-dual. The
normalized sums following the two separate lists give commuting
spherical algebras of $\Sp_4$ and $\Sp_2$ on the integral locus.
Changes of bases permute the lists and composition counts chains in
the summands. Section~\ref{sec:level} gives the rational endpoints
and reversal gives the adjoints.

In the spectral resolution of the two algebras we define the linear
functional $R$ by evaluating $\Pi C(\mu)\Pi$ at the auxiliary
character. If $u,v'$ are the auxiliary parameters, then
\begin{equation}\label{eq:compress}
 R(C(\mu))=\sum_{\alpha\sqcup\beta=\mu}
 p^{\rho_2\cdot\alpha+\beta-\rho_3\cdot\mu}P_\alpha(u)P_\beta(v').
\end{equation}
Here $\alpha$ is a two-part type, $\beta$ a one-part type, zeros
included, and $\sqcup$ means sorted merge. Each distinct pair occurs
once. The $P$ are the Satake polynomials of Section~\ref{sec:level}.
For powers the expansion in the ambient algebra must precede
compression. In general $R(C^2)$ differs from $R(C)^2$. Their
difference is the squared norm density of the part of $C$ leaving
the integral locus, since
$\Pi C^2\Pi-(\Pi C\Pi)^2=\Pi C(I-\Pi)C\Pi$.

Every line in the plane is isotropic. A $Z$-neighbor from a mixed
line, with nonzero projection to each summand, cannot split since
its cyclic overhang would split. The split $Z$ list is precisely a
line step in either factor. Thus
\[
 R(Z)=p^{-1}X+p^{-2}t,\qquad R(Y_2)=p^{-2}(Y+Xt),\qquad
 R(Y_3)=p^{-2}Yt,
\]
where $X,Y$ are the $\Sp_4$ column values and $t$ the first $\Sp_2$
row value. The symplectic group of the plane acts transitively on
its $p+1$ lines. They enter through the $\Sp_2$ algebra.

The count in Section~\ref{sec:statement} follows by choosing either
moving axis and a Lagrangian in the four-space. For the projector
all $p+1$ lines qualify, giving $(p+1)^2(p^2+1)$ choices.
At $p=3$ the counts are $80$ and $160$ among $1120$, respectively.
Even the smaller count times $p^{-3}$ does not decay. To exploit
paths that leave the split locus and return, we use the difference
of squares above.

\subsection{A coordinate bound for the auxiliary characters}\label{sec:aux}

To estimate the moments we shall need some control of the auxiliary
characters. For $\Sp_4\times\Sp_2\subset\Sp_6$ the two auxiliary
ranks are $a=2$ and $b=1$. We put $q=p^{-1}$. In either rank $n$
we denote the Satake parameter by $u$, inverting coordinates so
that $|u_i|\ge1$. The estimate we need is
\begin{equation}\label{eq:smallcoordinate}
                          \min_i |u_i|\le p .
\end{equation}
We first justify the unitarity needed for this assertion. The
starting measure on the integral locus need not be invariant under
a change of root. We obtain an invariant kernel by integrating the
inner products of transported sections.

For a fixed square-integrable section on the integral locus and a
split root $x$, let $\beta$ identify the model pair of lattices
with its summands by a choice of integral symplectic bases with
probability Haar law.
For model vertices $i,j$ let $G_{x,\beta}(i,j)$ be the inner product
of the section values at $\beta i,\beta j$ transported to $x$.
Its integral $K(i,j)=\int_x\mathbb E_\beta G_{x,\beta}(i,j)$, with
the lifted fundamental-set integral of Section~\ref{sec:common}, is
a positive semidefinite kernel.

Let $o$ be the model root, $a$ an element of the product of the two
local groups, $\delta$ the type of $(o,ao)$ and $d_\delta$ its
unweighted degree. We disintegrate over the image $y$ of $ao$
and apply the incidence lemma of Section~\ref{sec:model} to the
two entries of the Gram matrix. This gives
\[
 \begin{aligned}
 K(ai,aj)
 &=\int_x\frac{1}{d_\delta}\sum_{y\sim_\delta x}
     \mathbb E_{\beta\mid\beta ao=y}G_{x,\beta}(ai,aj)\\
 &=\int_y\frac{1}{d_{\delta^\vee}}\sum_{x\sim_{\delta^\vee}y}
     \mathbb E_{\beta'\mid\beta'a^{-1}o=x}G_{y,\beta'}(i,j)
 = K(i,j).
 \end{aligned}
\]
The same $\beta'=\beta a$ serves for both $i$ and $j$, and the two
density square roots give exactly the Jacobian on reversal.
Only finite quotients of the bases
are needed. Paths to a common endpoint agree on evaluation modulo the
level action by Section~\ref{sec:level}. Thus invariance holds after
integration without any invariance assumption on the starting law.

With one vertex at $o$ the other is averaged uniformly over its
type. We apply the construction to every spectral restriction of $w$.
For each type the kernel entry is the integral over the chosen
spectral set of its spectral value divided by the normalized degree
(the unweighted degree times the spherical weight). Countably many
finite vertex lists and Gram tests over
$\Q+\mathrm i\Q$ now give positive semidefinite kernels of the type
averages almost everywhere.

On completing the formal span of vertices modulo the nullspace of
this kernel, we obtain a continuous unitary representation by
translation, since finite lists have open stabilizers. The root vector is spherical and
an eigenvector for the spherical sums. Its squared equation residual
is obtained by evaluating the character on the square in the spherical
algebra and is zero by multiplicativity. This realizes both
characters unitarily.

A separate positivity property comes from the ambient algebra.
For any real polynomial $F$ in its columns, $\Pi F^2\Pi$ is positive.
Testing on spectral restrictions of $w$, first with rational
coefficients and then by
continuity, gives $R(F^2)\ge0$ simultaneously almost everywhere.
There is no assumption of independence between the two characters.

We prove~\eqref{eq:smallcoordinate} for all unitary spherical
characters in the two ranks by deforming the spherical functional.

We use the Bernstein relation and bases of Section~\ref{sec:exact}
\cite[Props.~3.6--3.7]{Lus}, with Iwahori algebra $\mathcal H$,
Laurent algebra
$\mathcal A=\C[z_1^{\pm1},\ldots,z_n^{\pm1}]$, finite Weyl group $W$
and spherical idempotent $e$. Moving the finite Hecke generators
against $e$ gives $\mathcal H e=\mathcal A e$ and
$e\mathcal H=e\mathcal A$. For the spherical character $\chi_u$,
\begin{equation}\label{eq:symmetrizer}
 \chi_u(efe)=\mathcal L_u(f)=
 \frac{\sum_{w\in W} c(wu)f(wu)}{\sum_{w\in W} c(wu)},\qquad
 c(z)=\prod_{\alpha>0}\frac{1-qz^{-\alpha}}{1-z^{-\alpha}}
 \quad(f\in\mathcal A),
\end{equation}
where the roots are those of $B_n$. Indeed on $\mathcal A e$ a
finite simple generator for the reflection $s_\alpha$ sends $f$ to
\[
 p\,s_\alpha f+(p-1)\frac{f-s_\alpha f}{1-z^{-\alpha}} .
\]
Pairing the terms at $z$ and $s_\alpha z$ in the sum multiplies
the functional by $p$ under this action. Thus applying the finite
symmetrizer $e$ leaves the functional unchanged. On invariant
Laurent polynomials it is evaluation at $u$, proving the formula.
The denominator is $\sum_{w\in W}q^{\ell(w)}$ by spherical
symmetrization at weight zero. All evaluations at coincidences use
regular continuation.

Suppose now that every $|u_i|>p$. The deformation we consider is
given for real $t\ge1$ by $u(t)=tu$, with $t$ denoting only the
deformation parameter here. Since $\chi_u$
is real on the self-adjoint spherical basis, $u$ and $\bar u$ are
in the same signed permutation orbit by Satake. Conjugation can only
permute the coordinates in this chamber. This remains true along
the path, so $\chi_{u(t)}$ is Hermitian. On $\mathcal H e$ consider
the continuous family of Hermitian forms
\[
 B_t(h_1e,h_2e)=\chi_{u(t)}(e h_2^*h_1 e).
\]
Here $*$ is the convolution adjoint. Since adjunction maps
$\mathcal H e$ onto $e\mathcal H$, the rank of $B_t$ equals that of
the bilinear pairing $(f_1,f_2)\mapsto\mathcal L_{u(t)}(f_1f_2)$
on $\mathcal A$.

The point of this deformation is that the rank stays constant, even
at repeated coordinates and at zeros of factors in the numerator
of~\eqref{eq:symmetrizer}. On disjoint neighborhoods of the distinct
points of $Wu$, let $d_t$
multiply each coordinate of modulus greater than one by $t$ and
each of modulus less than one by $t^{-1}$. This analytic change of
variables commutes with signed permutations and identifies $Wu$
with $Wu(t)$. In
\[
                      b_t(z)=c(d_t z)/c(z)
\]
we first cancel the unchanged root monomials. Each changing monomial is a
single coordinate or its inverse, or a product of two such entries
whose moduli are on the same side of one. At the orbit its modulus
is greater than $p$ or less than $p^{-1}$, both before and after the
change. Thus $b_t$ is an invertible analytic germ, even when the
canceled factors vanish or have poles. Off the walls the formula
gives
\begin{equation}\label{eq:germ}
            \mathcal L_{u(t)}(f)=\mathcal L_u\big(b_t\cdot(f\circ d_t)\big).
\end{equation}

To continue the formula to a wall we approach $u$ on a generic
line transverse to all vanishing denominator factors. Each summand has pole order at
most $n^2$, the number of positive roots. Only Taylor coefficients
through order $n^2$ at the orbit can therefore affect the limit.
Any such list of coefficients is realized by a Laurent polynomial,
by the Chinese remainder theorem for the powers of the distinct
maximal ideals. This defines the functional on the direct sum of
the local jet algebras and proves~\eqref{eq:germ} there by taking
limits. The same argument applies at $u(t)$, using the image of the
line under $d_t$. Pullback identifies the two jet algebras. The
remaining factor $b_t$ acts invertibly on one input of the bilinear
pairing, proving constancy of rank.

To deduce positivity along the path from constancy of rank, we
exhibit a fixed finite spanning list modulo the radical of $B_t$.
Indeed each $z_i$ satisfies the monic relation with polynomial
\[
                \prod_{j=1}^n (D-z_j)(D-z_j^{-1})
\]
in the indeterminate $D$, with central coefficients and constant
term one. In the pairing these coefficients act by their values
at $u(t)$, by~\eqref{eq:symmetrizer}. Reducing positive and negative
powers thus gives the monomials with every exponent between $0$ and
$2n-1$, applied to $e$. Their Hermitian matrix is continuous and of
constant rank. At $t=1$ it is positive semidefinite by the unitary
realization on the spherical vector. No nonzero eigenvalue can
change sign without a rank drop, so $B_t$ stays positive semidefinite.

Its nullspace is a left submodule since $B_t(hx,y)=B_t(x,h^*y)$.
The quotient is a finite-dimensional $*$-representation with the
class of $e$ a unit vector. Each unnormalized simple affine Hecke
generator is self-adjoint with eigenvalues in $\{p,-1\}$ by its
quadratic relation. For the simply connected group $\Sp_{2n}$ the
cocharacter lattice is the coroot lattice, so the affine simple
generators generate all of $\mathcal H$~\cite{IM}. At fixed $p$ each
spherical element thus has norm bounded independently of $t$.
Yet the last column on the class of $e$ has eigenvalue
\[
          P_{(1^n)}(tu)=t^n\prod_{i=1}^n u_i+O_{p,u}(t^{n-1})
\]
by its leading orbit sum. This contradiction proves
\eqref{eq:smallcoordinate}.

Returning to $X,Y,t$ in Section~\ref{sec:plane}, we obtain
\begin{equation}\label{eq:columncomparison}
              |Y|\ll\max(p^2,p|X|),\qquad |t|\le p+1 .
\end{equation}
Indeed, with $y_i=u_i+u_i^{-1}$ in rank two, triangularity gives
$X=y_1+y_2+O(1)$ and $Y=y_1y_2+O(1+|X|)$. One $|y_i|$ is at most
$p+1$, so the other is $O(p+|X|)$. The rank-one inequality follows
directly from the normalized degree.

\section{Second and fourth moments on the integral locus}\label{sec:moments}

We now estimate the contribution of paths leaving the integral
locus. We write $C_h=C(1^h,0^{3-h})$, so
$(C_0,C_1,C_2,C_3)=(1,Z,Y_2,Y_3)$. At an auxiliary spectral point let
\[
       V(L)=R((L-R(L))^2),\qquad K(L)=R((L-R(L))^4).
\]
We have no rate for the decay of the mass outside the integral
locus. A lower bound on the variance alone would therefore leave
the error in the two-step equation uncontrolled. We need both
estimates below for a \emph{single} column, which may depend on the
prime and the spectral point. In the proof we bound scaled products
through order four and compare limiting second moments. This avoids
the need for an unscaled fourth-moment bound for all three columns.
The closed formulas for both moments in Section~\ref{sec:identities}
concern specializations.

\begin{lemma}\label{lem:columnchoice}
For all sufficiently large $p$, at every pair of unitary spherical
characters for which $R$ is positive on squares, some
$L\in\{Z,Y_2,Y_3\}$ satisfies
\begin{equation}\label{eq:variance}
                 V(L)\ge c_0>0,\qquad K(L)\le C V(L)^2
\end{equation}
with absolute constants $c_0,C$.
\end{lemma}

\begin{proof}
Since the auxiliary column values can grow with the prime, we
first rescale all three ambient columns by powers of a common
parameter. We write $(X_0,X_1,X_2)=(1,X,Y)$ and $(T_0,T_1)=(1,t)$ for
the two lists of column values. For $0<\vartheta\le1$
we put
\[
 \begin{gathered}
 d(i,j)=i+2j-ij=2-(2-i)(1-j),\\
 z_{ij}=z_{ij}(\vartheta)=\vartheta^{i+j}q^{d(i,j)}X_i T_j,\qquad
             M=\max_{0\le i\le2,\ 0\le j\le1}|z_{ij}|\ge1 .
 \end{gathered}
\]
Then $\vartheta^h R(C_h)=\sum_{i+j=h}z_{ij}$ by~\eqref{eq:compress}.

The usefulness of this normalization is that for $1\le s\le4$ and
$0\le h_\nu\le3$ we have
\begin{equation}\label{eq:commonbound}
 \left|R\left(\prod_{\nu=1}^s \vartheta^{h_\nu} C_{h_\nu}\right)\right|
 \ll M^s .
\end{equation}
To see this, we list the column heights of any type $\lambda$ of
width at most $s$ in decreasing order, padding with zeros. In the expansion
of its spherical polynomial in products of columns, every height
list $I'$ has tail sums at most those of the original list $I$.
Indeed the product with heights $I$ has leading type $\lambda$
with coefficient one. Each lower type $\mu$ has every initial row
sum at most that of $\lambda$. For any integer $r\ge0$,
\[
 \sum_i(\mu_i-r)_+
    =\max_k\left(\sum_{i=1}^k\mu_i-kr\right)
    \le \sum_i(\lambda_i-r)_+ .
\]
These are the sums of the column heights after position $r$.
Triangular inversion preserves the inequalities. In both directions
all coefficients are bounded and converge to the character coefficients
at $q=0$ by Section~\ref{sec:level}.

We first expand the ambient product in types. Their widths are at most
$s$ and their sizes at most $\sum_\nu h_\nu$. In a split of such a
type, let $I=(i_\nu)$ and $J=(j_\nu)$ be the height lists of its two
parts. The heights add at each position, and the exponent of $q$
in~\eqref{eq:compress} is
\[
                  D(I,J)=\sum_\nu d(i_\nu,j_\nu).
\]
Indeed $\rho_n\cdot(1^h,0^{n-h})=nh-h(h-1)/2$. We next expand
each auxiliary type in column products. Passing from $I$ to $I'$
cannot increase $D$, since the coefficients $1-j_\nu$ are nonnegative
and nondecreasing. This follows by summing the tail inequalities with
weights given by successive differences of these coefficients, starting
from zero. The same reasoning then applies to $J$ with coefficients
$2-i'_\nu$. Consequently each term
apart from its bounded coefficient is
\[
 q^{D(I,J)-D(I',J')}\,
 \vartheta^{\sum_\nu(h_\nu-i'_\nu-j'_\nu)}
 \prod_{\nu=1}^s z_{i'_\nu j'_\nu}.
\]
Both exponents are nonnegative. This proves~\eqref{eq:commonbound},
and a strict decrease in $D$ gives $o(M^s)$ as $p\to\infty$.

Suppose the lemma fails. We can then find examples with primes
tending to infinity such that in the $j$th example every column
satisfies $V<1/j$ or $K>j V^2$. Whatever the choice of scales, the
variables $F_h=\vartheta^h C_h/M$ have bounded fourth centered
moments by~\eqref{eq:commonbound}. Hence $V(F_h)\to0$ for
each $h$. Otherwise $V(C_h)\ge V(F_h)$ would stay bounded below on
a subsequence and $K(C_h)/V(C_h)^2$ would stay bounded there.
Positivity on squares and Cauchy--Schwarz now give
\[
             R(F_h F_\ell)-R(F_h)R(F_\ell)\longrightarrow0 .
\]

We are thus free to choose the scale so that some pair of height
less than three survives in the limit. Let $a_{ij}=|z_{ij}(1)|$.
If $a_{21}\le\max_{i+j<3}a_{ij}$ we take $\vartheta=1$.
Otherwise we set
\[
 \vartheta=\max_{i+j<3}
       \left(\frac{a_{ij}}{a_{21}}\right)^{1/(3-i-j)} .
\]
Since $a_{00}=1$, the second case has $a_{21}>0$ and
$0<\vartheta<1$. At this scale every earlier magnitude
$\vartheta^{i+j}a_{ij}$ is at most $\vartheta^3a_{21}$, with
equality for each maximizing ratio. Thus in both cases some pair
of height below three attains $M$, and if $\vartheta<1$ the full
pair $(2,1)$ also attains it.

Passing to a subsequence, we may assume that $\vartheta\to\theta$
and $z_{ij}/M\to\xi_{ij}$ for all six pairs. We call a pair active
if $\xi_{ij}\ne0$. Finiteness gives $\max_{i+j<3}|\xi_{ij}|=1$.
For $i<i'$ and $j<j'$,
\[
 z_{ij'}z_{i'j}=q^{(i'-i)(j'-j)}z_{ij}z_{i'j'} .
\]
Thus the active pairs form a chain in the coordinatewise order.
There is at most one at each height $h=i+j$, with value
$m_h=\sum_{i+j=h}\xi_{ij}=\lim R(F_h)$. An absent height has value
zero. We keep all six pairs in the algebraic comparisons below,
including those that the size estimates will subsequently eliminate.

To compare the second moments in the two algebras we need an
explicit character formula for types with two columns. In rank
$n=1,2,3$ let $[h,\ell]$ denote the type with column heights
$n\ge h\ge\ell\ge0$. At $q=0$ write $E_i$ for the column character,
$E_0=1$, $E_i=0$ for $i<0$ and $E_{n+1}=E_n$ by exterior duality.
The character of $[h,\ell]$ is
\begin{equation}\label{eq:twocolumn}
 E_h E_\ell-E_{h+1}E_{\ell-1}-E_{h-1}E_{\ell-1}+E_h E_{\ell-2}.
\end{equation}

For completeness we derive this identity from the Weyl
formula~\cite{FH}. Let $v_i=z_i+z_i^{-1}$ and let
$E(x)=(1+x)\prod_i(1+v_i x+x^2)$ be the exterior generating
function. We define the monic polynomials $D_r$ of degree $r$ by
\[
 D_r(z+z^{-1})=
 \frac{z^{r+1/2}-z^{-r-1/2}}{z^{1/2}-z^{-1/2}} .
\]
For a list $v$ of length $m$, let $\Delta(v)$ be the determinant
with rows indexed by its entries and columns $D_0,\ldots,D_{m-1}$.
It is the Vandermonde determinant. With $A=-x-x^{-1}$ and
$B=-y-y^{-1}$ we get
\[
 (1-y/x)(1-xy)E(x)E(y)=
 -x^n y^{n+1}(1+x)(1+y)\frac{\Delta(v,A,B)}{\Delta(v)} .
\]
Since $(1+x)D_r(A)=(-1)^r(x^{-r}+x^{r+1})$, the coefficient of
$x^h y^\ell$ on the right selects columns of degrees $n-h$ and
$n+1-\ell$ in the last two rows. The cofactor sign cancels the
prefactor and the two signs from $D_r$. The remaining degrees, in
decreasing order, are $n-i+\lambda_i$ for $\lambda=[h,\ell]$.
The minor divided by $\Delta(v)$ is therefore the Weyl character.
On the left the same coefficient is~\eqref{eq:twocolumn}.

We can now compute $\lim \vartheta^{h+\ell} R(C([h,\ell]))/M^2$
in two ways. In the ambient algebra, factorization of the limiting
second moments allows us to use~\eqref{eq:twocolumn} with the $m_i$,
assigning a factor $\theta$ to each unit of lost height, including
one for the fold $E_4=E_3$. On the split side the possible plane
heights are $(s,t')=(0,0),(1,0),(1,1)$ whenever
$2\ge h-s\ge\ell-t'\ge0$. We apply~\eqref{eq:twocolumn} to
$[h-s,\ell-t']$ and $[s,t']$ separately and pair the resulting
heights in order. Only terms of unchanged $D$ can survive. Each such
product with pairs $(i,j),(i',j')$ contributes, with its sign,
\[
              \theta^{h+\ell-i-j-i'-j'}\xi_{ij}\xi_{i'j'} .
\]
A power with exponent zero is one also at $\theta=0$.
The proof of~\eqref{eq:commonbound} bounds the scaled monomials
on both sides, so the coefficient errors in using $q=0$ are $o(1)$
even for unbounded auxiliary values.

A transfer $(u,v)\mapsto(u+1,v-1)$ in one list decreases $D$ by
the difference of the two heights in the opposite list. It can
survive only if those heights agree. Two simultaneous transfers
strictly decrease $D$, since after the first transfer the changed
list is strictly decreasing. A drop in the second height without
an increase in the first, including a folded transfer, can survive
only if the opposite second height is at its rank bound. Indeed
one may change this list first in the cost comparison, and the
coefficient of its second height must vanish.

By the chain property the leading products on the split side sum
to $m_hm_\ell$. After subtraction of this common term the two
entries in each row of the following table must agree.
\begin{center}
\small
\begin{tabular}{@{}cll@{}}
 \toprule
 Type & Ambient & Split\\
 \midrule
 $[1,1]$ & $-m_2m_0-\theta^2m_0^2$ & $-\xi_{20}m_0$\\
 $[2,1]$ & $-m_3m_0-\theta^2m_1m_0$ & $0$\\
 $[3,1]$ & $-\theta m_3m_0-\theta^2m_2m_0$ & $0$\\
 $[2,2]$ & $-m_3m_1-\theta^2m_1^2+\theta^2m_2m_0$
         & $-m_3\xi_{01}-\theta^2\xi_{01}^2$\\
 $[3,2]$ & $-\theta m_3m_1-\theta^2m_2m_1+\theta^2m_3m_0$
         & $-\theta m_3\xi_{01}-\theta^2\xi_{11}\xi_{01}$\\
 $[3,3]$ & $-\theta m_3m_2-\theta^2m_2^2+\theta^2m_3m_1$
         & $-\theta m_3m_2-\theta^2m_2^2+\theta^2m_3\xi_{01}$\\
 \bottomrule
\end{tabular}
\end{center}

For example, $[2,2]$ splits as $[2,2]$ with the empty plane type
or as $[1,1]$ in both factors. The first split retains only
$\xi_{20}^2$. In the second, the character product is
$(X_1^2-X_2-1)(T_1^2-T_1-1)$ at $q=0$. Only terms with $T_1^2$
retain cost four. They yield $\xi_{11}^2-m_3\xi_{01}
-\theta^2\xi_{01}^2$. For $[3,3]$ the sole split gives
$(X_2^2-X_2X_1-X_1^2+X_2)(T_1^2-T_1-1)$. All terms with
$T_1^2$ and just the terms with $X_2^2$ among the others retain
cost four. Here $\xi_{20}+\xi_{11}=m_2$ and
$\xi_{20}^2+\xi_{11}^2=m_2^2$.

We return to the choice of scale. By~\eqref{eq:columncomparison},
at every scale
\begin{equation}\label{eq:saturation}
 |z_{20}|\ll \vartheta^2 |z_{00}|+\vartheta|z_{10}|,\qquad
 |z_{i1}|\ll \vartheta |z_{i0}|\quad(i=0,1).
\end{equation}
In fact $|z_{01}|/M\le q^2(p+1)=q+q^2$, so $\xi_{01}=0$.
Let $\Delta_{h\ell}$ be the ambient entry minus the split entry
in the table. Each difference vanishes.

When $\theta>0$, the first square and a combination of the last
two squares give
\[
 \begin{aligned}
 0&=\Delta_{11}=-m_0(\xi_{11}+\theta^2m_0),\\
 0&=\theta^2\Delta_{22}+\Delta_{33}
          =\theta^4(m_2m_0-m_1^2).
 \end{aligned}
\]
The folded last row cancels the term in $m_3m_1$. If $m_0\ne0$,
then $\xi_{11}=-\theta^2m_0\ne0$, forcing $\xi_{20}=0$ by
incomparability. Hence $m_2m_0=-\theta^2m_0^2$ also when $m_0=0$.
The column values are real by self-adjointness, so
$m_1^2+\theta^2m_0^2=0$ forces $m_0=m_1=0$. Now
$\xi_{10}=m_1=0$ and~\eqref{eq:saturation} gives
$\xi_{20}=\xi_{11}=0$.

If $\theta=0$, then eventually $\vartheta<1$, so $|m_3|=1$.
Equation~\eqref{eq:saturation} directly gives
$\xi_{20}=\xi_{11}=0$, and rows $[2,1]$ and $[2,2]$ give
$-m_3m_0=-m_3m_1=0$. Thus in either case every earlier entry
vanishes, contradicting $\max_{i+j<3}|\xi_{ij}|=1$.
\end{proof}

\subsection{Applying the two-step equation}\label{sec:leakage}

Let $\sigma$ be the auxiliary spectral measure of $w$. For each
sufficiently large $p$ we select at each spectral point the first
of $Z,Y_2,Y_3$ satisfying~\eqref{eq:variance}. This choice is
measurable by~\eqref{eq:compress} and partitions the spectrum up
to a null set.
On the subset $S_L$ for a given choice $L$, let $a$ be its real
ambient eigenvalue and put
\[
       D_L=R((L-a)^2)=V(L)+(R(L)-a)^2\ge c_0 .
\]
Then $R((L-a)^4)\le 8(K(L)+(R(L)-a)^4)\le C'D_L^2$.
Indeed $8(x^4+y^4)-(x+y)^4=(x-y)^2(6(x+y)^2+(x-y)^2)$, so
positivity on squares suffices.

The order of the two operations matters. We first apply the bounded
auxiliary multiplier given by $f=1/D_L$ on $S_L$ and $f=0$ off it.
We then form
\[
                y=(L-a)^2\bigl((\one_{S_L}/D_L)w\bigr)
\]
in the ambient space. No commutation of $f$ with $L$ is used.
Since $fw$ lies on the integral locus, compression at the endpoints
of the fourth power gives
\[
       \norm y^2=\int_{S_L} D_L^{-2}R((L-a)^4)\dd\sigma
                       \le C'\norm w^2 .
\]
Its pairing with $v$ vanishes by self-adjointness and the ambient
eigen-equation. Compression of the square gives
\[
 \sigma(S_L)=\int_{S_L} D_L^{-1}R((L-a)^2)\dd\sigma
             =\langle y,w\rangle=\langle y,w-v\rangle
             \le\sqrt{C'}\,\norm w\,\norm{v-w}.
\]
Summing over the three choices gives
$\norm w^2\le3\sqrt{C'}\,\norm w\,\norm{v-w}$, contradicting
\eqref{eq:integral}. This excludes the rational symplectic plane
without any bound on the ambient Satake parameters.

\subsection{\texorpdfstring{T\kern0.06em w}{Tw}o boundary examples}\label{sec:identities}

The constants in Lemma~\ref{lem:columnchoice} are uniform even for
characters approaching an exceptional value as $p$ varies. Two
examples explain the roles of the full pair and the second column.
Neither example requires global occurrence.

For the example with repeated coordinates we first compute the
variance of the first column for arbitrary auxiliary characters,
\begin{equation}\label{eq:generalvariance}
 V(Z)=(1-q^4)(1+q)+(1-q)q^2Xt .
\end{equation}
To see this, write $Z_n$ for the first column in rank $n$ and
$[r]_q=(1-q^r)/(1-q)$. The multiplication rule in
Appendix~\ref{app:pieri} gives
\[
 Z_n^2=C(2)+(1+q)C(1,1)+(q^{n-1}-q^n)Z_n+[2n]_q
\]
with $C(1,1)$ omitted in rank one. On compressing the rank-three
square by~\eqref{eq:compress}, the terms from $C(2)$ are $q^2$ times
the rank-two row and $q^4$ times the rank-one row. Eliminating these
rows by the same squares in ranks two and one and subtracting
$(qX+q^2t)^2$ gives~\eqref{eq:generalvariance}.

For normalized Siegel induction
$\operatorname{Ind}_{P}^{\Sp_4}(\one_{\GL_2})$, the parameter
$(p^{1/2},p^{-1/2})$ is Weyl-equivalent to a repeated pair. Writing
$y_i=u_i+u_i^{-1}$, the rank-two columns give
\[
 \begin{aligned}
 X&=y_1+y_2+1-q^2=2(p^{1/2}+p^{-1/2})+1-q^2,\\
 Y&=y_1y_2+(1-q)(y_1+y_2+2)\\
  &=p+2p^{1/2}+4-p^{-1}-2p^{-3/2}.
 \end{aligned}
\]
Thus $q^2Yt$ need not vanish in the limit when $t$ has order $p$.
Yet $M=O(1)$ at $\vartheta=1$, and uniformly for $|t|\le p+1$,
\eqref{eq:generalvariance} gives $V(Z)=1+O(p^{-1/2})$ while
\eqref{eq:commonbound} gives $K(Z)=O(1)$.

The second example shows why the first column alone cannot suffice.
For the trivial $\Sp_4$ character the parameter is $(p^2,p)$,
so $X=q^{-2}(1+q)(1+q^2)$. With $s=t+1+q$ we have in this specialization
\begin{equation}\label{eq:Zmom}
       V(Z)=(1-q^4)s,\qquad K(Z)=(1-q^4)s^2[2+q^4(s-1)] .
\end{equation}
Thus $s\ge0$ by positivity, and $s\le p+2+q$ by degree.
At $s=0$ with the same trivial factor we have
\begin{equation}\label{eq:Ymom}
       V(Y_2)=1-q^4,\qquad K(Y_2)=(1-q^4)(3+q^4+q^8).
\end{equation}
The first variance vanishes at $t=-1-q$, whereas $t=-1$ gives
$s=q$. The second column has positive variance at the exact zero.
An endpoint calculation alone gives no uniform choice throughout
a shrinking neighborhood. Appendix~\ref{app:moments} proves the
specialized identities independently of Lemma~\ref{lem:columnchoice}.

\section{The direction with one moving pair}\label{sec:last}

We return to the difficulty posed by one moving pair in degree
three. The kernel in Section~\ref{sec:returns} could support $\Sp_4$,
and the count there gives no saving in this case. We shall instead
show that a positive part with $V=0$ in Section~\ref{sec:leaves}
would force a fixed real symplectic plane to be rational after frame
transport. Section~\ref{sec:leakage} excludes this for any limiting
data. The argument applies in either direction of time.

\subsection{Pointwise information from zero leaf symmetry}\label{sec:information}

Suppose that $V=0$ on a set of positive measure. We restrict to
this event, normalize and apply Section~\ref{sec:entropy} with a
positive-measure compact set $B$. On the whole space we form a
partition $\calD$ with the return labels $\calP$ in $B$ and one
extra symbol outside. It has finite entropy.
Let $\calF$ be the sigma algebra of $\Phi$. It is invariant under
the invertible $T_0$ since dilation of projective measures is invertible.

On $B$ we obtained the $o(n)$ bound on conditional entropy in
Section~\ref{sec:entropy} without using a flag estimate. It implies
that the next return label is determined almost surely by $\Phi$
and the present and infinite past return labels. Indeed, in the
$j$th increment of the entropy chain rule for the return process,
the present
$\Phi$ and all labels through $j$ determine the initial $\Phi$ by
inversion of the dilation for the recorded elapsed time. Thus, by
stationarity under the induced map, the increment is the entropy
of the next return label given the present $\Phi$ and the
return history back through $j$ steps.
These quantities decrease to the entropy given the full history.
Their Ces\`aro limit is zero.

On the full time-one system the infinite past and present symbols
give the latest visit to $B$ and the time since that visit whenever
there was one. We can then recover $\Phi$ at that visit and all
prior return labels. The recorded duration gives the next return
time. Almost surely a point
with no past visit has no future visit by recurrence. Thus the next
time-one symbol is determined by $\calF$ and the past through the
present. In particular for almost every $x$ under the restricted
probability,
\begin{equation}\label{eq:info}
              -\log\nu_{\Phi(x)}(\calD_{-n}^n(x))=o(n),
\end{equation}
where the atom uses all times from $-n$ to $n$.

For the pointwise conclusion, let $f_j$ denote the information of
the current symbol, namely the negative logarithm of its conditional
probability given $\calF$ and $j$ preceding symbols. Martingale
convergence gives $f_j\to0$ almost surely.
The supremum of the $f_j$ is integrable. For an atom of mass $a$ the
probability of being in that atom and ever seeing its conditional
probability below $\exp(-s)$ is at most $\min(a,\exp(-s))$, as
one sees by partitioning according to the first such index and
integrating conditional probabilities. The integral of the sum
of these bounds is at most $1+H(\calD)$.
By the conditional chain rule the left side of~\eqref{eq:info} is
\[
                   \sum_{t=-n}^n f_{t+n}(T_0^t x).
\]
For $t+n\ge j$ the terms are controlled by the two-sided ergodic
average of $\sup_{i\ge j}f_i$, whose limit decreases to zero as $j$ increases.
Any fixed number of initial terms divided by $n$ tends to zero by
integrability and the first Borel--Cantelli lemma. This
proves~\eqref{eq:info}.

We now use the geometry of a two-sided name. For a typical $x\in B$
with lift $g_0$ let $H_x=g_0Hg_0^{-1}$. We work in bounded small
lift charts as in Section~\ref{sec:entropy}. In both directions
positive asymptotic visit frequency gives visits
to $B$ at distances $n-o(n)$ within the name. Common labels propagate
small logarithmic displacements between these visits. The expanding
and contracting components at time zero are both $O(\exp(-n/2))$
for every sufficiently large $n$. Thus every point of the centered
name has a lift $g$ in the initial chart with
\[
                      \norm{gHg^{-1}-H_x}\le C\exp(-n/2).
\]
Indeed the remaining displacement commutes with $H$. This controls
commutators in the original bounded coordinates without conjugating
by a large reducing matrix.

\subsection{The commutant of short returns}\label{sec:short}

We consider all two-step paths with every non-row candidate at primes
up to $P=\exp(\gamma n)$, where $\gamma>0$ is sufficiently small.
For these paths we include every rational \emph{symplectic} matrix
$R$ taking lifts in the name to lifts in it, with the left level
corrections and normalized $\Sp$ branches. Their real norms and inverse norms are bounded and
their denominators are at most $P^C$. They satisfy
\[
                         \norm{[R,H_x]}\le C\exp(-n/2).
\]
Let $\calA$ be their simultaneous endomorphism commutant, a rational
associative algebra closed under symplectic adjoint. We write $\fa$ for
its skew part. The integral pivot argument of Section~\ref{sec:flags}
in the original coordinates gives $\widetilde H$ in the real $\fa$ at distance
at most $P^C\exp(-n/2)$ from $H_x$, and a rational basis of height
at most $P^C$. All exponents $C$ can be fixed in advance,
independently of $x$ in compact charts, $n$ and the number of
returns. We allow for the bounded number of field operations,
determinants and polynomial choices below before decreasing $\gamma$.
In particular we may arrange throughout that
$P^C\exp(-n/2)\le\exp(-n/3)$.

If $\fa$ contains a matrix with at least four nonzero eigenvalues
counted with multiplicity, it contains a rational one of height at
most $P^C$. Indeed, a characteristic coefficient of degree zero or
two is nonzero, so interpolation on a bounded grid suffices to find
such a matrix. We may use its semisimple part
for Section~\ref{sec:returns} with $z\le1$. The prime exclusions here
and below cost $O(1)$ primes in $[\sqrt P,P]$ since their product is
at most $P^C$. Equation~\eqref{eq:return} gives a bound $C\exp(-cn)$
on this name for $\nu_{\Phi(x)}$, contradicting~\eqref{eq:info} for
all sufficiently large $n$. The conditional probability satisfies
all the equations simultaneously for almost every $x$.

Thus every skew element has at most two nonzero eigenvalues, also
over $\C$ by polynomial identity. Since $\tr((\widetilde H)^2)$ is
close to two, the same grid argument gives a rational element with
nonzero trace of its square. Its semisimple part $D$ has a nondegenerate moving
plane $E$ and a four-dimensional symplectic kernel $W$. Both projections
belong to $\calA$ and are rational of height at most $P^C$. Each $R$
acts on $E$ by inverse scalars $\chi_+(R),\chi_-(R)$ on the two
eigenlines of $D$ over a field of degree at most two. Every skew
element in the $W$ corner of $\calA$ is nilpotent, since otherwise
adding it to $D$ gives at least four nonzero eigenvalues.

The remaining issue is whether the two summands can mix. The corner
of maps $E\to W$ in $\calA$ consists of the intertwiners for all
the listed $R$. There are four possibilities.

\paragraph{Vanishing corner.}
By adjunction the reverse corner vanishes as well.
Then $\widetilde H$ is block diagonal and its $W$ block is nilpotent. Its two
eigenvalues near $\pm1$ lie on $E$. The spectral projector of $\widetilde H$
onto these eigenvalues is precisely the rational projection onto $E$
along $W$. It differs from $H_x^2$ by at most $C\norm{\widetilde H-H_x}$ by
spectral separation on circles of radius $1/4$ centered at $\pm1$
and the resolvent identity. Boundedness of $g_0$ and its inverse
makes this uniform.

\paragraph{Only one eigenline has nonzero image.}
Suppose $\chi_+,\chi_-$ differ on the list and only one eigenline
admits a nonzero image in $W$. The other line is rational, since
otherwise field conjugation exchanges the two possibilities. Solving
the eigenline equations gives height at most $P^C$. Every element
of $\calA$ preserves that line. In the order given by this line, $W$
and the other line, $\widetilde H$ is upper triangular in blocks. Its $E$
corner commutes with a diagonal with distinct entries and skewness
forces the opposite zero block. Its $W$ corner is nilpotent. Thus
the fixed line has eigenvalue near $1$ or $-1$ and is within
$C\norm{\widetilde H-H_x}$ in angle of the corresponding line of $H_x$.

This is impossible at our typical $x$. For a primitive vector of
length at most $P^C$ on the rational line, one of the times $\pm n/8$
makes the corresponding lattice vector have length at most
\[
           CP^C\big(\exp(-n/8)+\exp(n/8)\exp(-n/3)\big).
\]
For small $\gamma$ this contradicts the sublinear log-shortest-length
bound in both directions, proved as at the end of
Section~\ref{sec:flags} for time steps $1/8$.

\paragraph{Distinct characters and two nonzero images.}
Taking one nonzero image from each line gives two independent
vectors. They are perpendicular, since a nonzero pairing would give
a nondegenerate
invariant plane in $W$ on which the skew diagonal with entries $1,-1$,
extended by zero on the perpendicular, would belong to $\fa$, which
is impossible. We may take rational images for split $D$ and
conjugate vectors for nonsplit $D$. They span a rational Lagrangian
$F$ in $W$. The action on $F$ has determinant one and is diagonal
in this pair over the splitting field.

\paragraph{Equal characters and nonzero corner.}
If $\chi_+=\chi_-$ on the list, each $R$ acts on $E$ by a sign.
A nonzero rational intertwiner gives a rational line $F$ in $W$
with the same sign action.

In the last two cases all choices follow from linear equations of
bounded dimension over $\Q$ or a quadratic algebra of height at most
$P^C$. Clearing denominators and taking norms of nonzero minors
keeps bases, complementary pairs and change-of-basis determinants
good outside primes dividing an integer at most $P^C$. A bounded
independent set of rows suffices for the intertwiner systems. In the
nonsplit case an eigenvector image and its conjugate are independent
since the two characters differ for some $R$.

\subsection{Counting the last two cases}\label{sec:lastcount}

In both cases the additional invariant subspace restricts the
number of local endpoints. At good primes the $E$ action contributes
boundedly many possible local lattices for bounded type. It is
diagonal in a fixed integral eigenbasis over an unramified extension,
with bounded integer
valuations. Extension of scalars determines the original lattice.
Likewise the action on $F$ contributes boundedly many $F$ lattices,
with absolute determinant one locally in both cases.

For the $W$ block of type $(a,b)$ with $a\ge b\ge0$ we use the
parabolic stabilizing $F$ in $\Sp_4$. Its Levi is $\GL_2$ for a
Lagrangian and $\GL_1\times\Sp_2$ for a line. The normalized
parabolic constant term of $C_W(a,b)$ has bounded coefficients in
the normalized Levi basis by transitivity of Satake and bounded
triangular changes of basis in Section~\ref{sec:level}. The weights
in its support have each absolute coordinate at most $a$ by containment
in the convex hull of the signed orbit. Indeed the torus transform
of the Levi function equals the original transform. Expanding in Levi
orbit sums and inverting the triangular character formula introduces
only weights in this convex hull.

At a fixed Levi lattice with determinant of the $\GL$ part a unit
the modulus factor is one. Its constant-term value is exactly
$p^{-2a-b}$ times the number of full lattice endpoints above it.
Indeed, we integrate the indicator at $mn$ over the upper radical
with integral volume one, for fixed Levi representative $m$. Right
multiplication by integral radical elements gives precisely the fibers of the
endpoint list in this parametrization. Iwasawa decomposition and
parabolic integral intersection give the projection to Levi lattices.

For a Lagrangian the boundedly many $\GL_2$ lattices contribute
$O(1)$ in normalized coefficients since the individual weights are
at most one. For a line the $\GL_1$ choice is bounded. The sum over
residual $\Sp_2$ types $t\le a$ is $O(p^a)$, using $O(p^{2t})$ lattices
of weight $p^{-t}$. In either case there are at most $Cp^{3a+b}$
endpoints on $W$. For ambient type $\mu=(\mu_1,\mu_2,\mu_3)$ the
$W$ exponents are two of its entries, so
\[
                  3a+b\le3\mu_1+\mu_2\le\rho\cdot\mu
\]
with a strict saving for non-row types. Lemma~\ref{lem:nonrow}
and~\eqref{eq:return} now contradict~\eqref{eq:info} in both cases.
The estimates hold simultaneously for the selected primes since
the rational systems were formed before selection.

\subsection{The surviving rational plane}\label{sec:surviving}

For almost every $x\in B$ and \emph{every sufficiently large integer}
$n$, only the vanishing corner case remains. Thus $H_x^2$ is within
$\exp(-n/3)$ of a rational matrix of height at most $\exp(C\gamma n)$.
Approximants at consecutive $n$ must agree. Otherwise in one entry
their distance is at least $\exp(-C\gamma(2n+1))$, exceeding the sum
of the errors for small $\gamma$. They stabilize, so $H_x^2$ is
rational. Here the pointwise assertion~\eqref{eq:info} is essential.
Approximation along a sparse subsequence would be insufficient.

A countable exhaustion by compact sets $B$ now shows that on the
$V=0$ part the fixed projector $H^2$ has rational conjugate
$g_0H^2g_0^{-1}=H_x^2$ almost surely. This part retains the equations.
Section~\ref{sec:common} now supplies the marked unit section excluded
in Section~\ref{sec:leakage}. The reduction of
Section~\ref{sec:algebra} therefore applies in the final direction too.

\section{Conclusion and classical inputs}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Every subsequence admits a further subsequence with an ordered
frame limit as in Section~\ref{sec:frames}. By
Proposition~\ref{prop:tight} there is no loss of mass, so $\lambda=1$.
The first symbol equation ensures that every limiting ordered
direction has a nonempty moving block. For at least two moving
coordinates we obtain nonzero expanding invariance from
Sections~\ref{sec:returns}--\ref{sec:leaves}. For one moving
coordinate the same conclusion follows from Sections~\ref{sec:leaves}
and~\ref{sec:last}.

Under the conditioning of Section~\ref{sec:algebra}, any non-Haar
part would give an isotropic mark excluded by
Proposition~\ref{prop:tight} or a symplectic plane excluded by
Sections~\ref{sec:plane}--\ref{sec:moments}. The full stabilizer Lie
algebra gives Haar probability because the real symplectic group is
connected. Thus $c=1$. Upon projection of the ordered frames to
the original full-level position space, the packet comparison on
compact tests in Section~\ref{sec:frames} and tightness give the
claimed weak convergence. Since we began with an arbitrary
subsequence, the convergence holds along the full sequence.
\end{proof}

\paragraph{Classical results.}
We recall where the principal inputs enter the argument. No prior
arithmetic quantum unique ergodicity theorem is used.
\begin{itemize}
\item Borel--Harish-Chandra~\cite{BHC} gives reduction theory and
finite covolume. The tail maximum uses individual rapid decrease on
Siegel sets~\cite[Thm.~A]{MS} and finiteness at fixed infinitesimal
character and $K$-type~\cite[Thm.~1.7]{BJ}, which refers to
Harish-Chandra~\cite[Thm.~1]{HC}.
The prime number theorem for a fixed reduced progression
\cite{Davenport} supplies the primes.
\item Normalized constant terms are transitive by successive
unipotent integration and multiplication of the modulus factors.
For the Satake isomorphism and the spherical and index formulas
we use~\cite[Thms.~2, 3, 5 and \S9]{Sat} and
\cite[Ch.~IV, (4.1.2)]{Mac}.
The affine length and quadratic relations~\cite[Thms.~2.16, 3.3, 3.5]{IM} and Bernstein's
presentation and center theorem~\cite[Props.~3.6, 3.7, 3.11]{Lus}
enter the translation identity and the deformation argument.
For the same normalizations see
\href{https://arxiv.org/abs/math/0309168}{Haines--Kottwitz--Prasad},
(1.15.2), Lemma~2.3.1, \S4.6 and Theorems~5.5.1 and~5.6.1.
For the Weyl character formula, exterior powers and harmonic
symmetric tensors see~\cite{FH}.
\item The unramified Cartan and Iwasawa decompositions and hyperspecial
integral models are used at good reduction
\cite[I, \S\S4, 7.3 and II, \S\S4.6, 5.2]{BT},
\cite[\S\S2.6, 3.3, 4.1--4.6]{Mac}. Lang's theorem
over finite fields \cite{Lang} and smooth lifting handle components.
We use the classical theory of linear algebraic groups \cite{Borel},
including Jordan decomposition, triangularization of unipotent groups
and complete reducibility for reductive groups in characteristic zero.
\item Ratner's classification \cite{Ratner} is used only for a
probability ergodic under a group generated by Ad-unipotent
one-parameter subgroups on a finite-volume lattice quotient in
Section~\ref{sec:envelope}. The containment of the stabilizer
algebras and the passage to a rational envelope are proved there.
\item We use the closed subgroup theorem, Haar measure, Plancherel's
theorem, the spectral theorem for commuting bounded self-adjoint
operators \cite[Ch.~VII]{ReedSimon}, disintegration on standard
Borel spaces~\cite[Ch.~6]{Kallenberg}, martingale convergence,
the first Borel--Cantelli lemma, the pointwise ergodic theorem, recurrence,
ergodic decomposition and conditional entropy identities
\cite{CFS,Walters}. The kernel and return-partition arguments are
given in Sections~\ref{sec:frames}, \ref{sec:leaves} and~\ref{sec:last}.
\end{itemize}

\paragraph{Finite computations.}
The accompanying \texttt{verify.py} reproduces the rational
interpolations in Appendix~\ref{app:moments} and verifies all
Laurent coefficients in the 19 cases of~\eqref{eq:twocolumn}
after multiplication by the Weyl denominator. It checks the six
comparisons in Lemma~\ref{lem:columnchoice} on singleton and
comparable two-point supports. These determine the quadratic forms
on a chain by polarization, with seven evaluations for degree at
most six in $\theta$. The choice of scale and the general variance
formula have additional finite tests, as do the lattice, incidence
and shift calculations. The program does not verify
the uniform bounds, passage to limiting measures or rigidity arguments.

\appendix
\section{Moment identities at the boundary}\label{app:moments}

We give the multiplication rule behind~\eqref{eq:generalvariance}
and two calculations for the trivial $\Sp_4$ character. Both expand
powers before compressing. They use the same rank-one recurrence
and centering, but obtain the ambient products differently.

\subsection{Multiplication by the first column}\label{app:pieri}

We retain the notation $Z_n$ and $[r]_q$ of Section~\ref{sec:identities}.
For a type $\lambda$ with $z$ zeros and $b_j$ parts of size $j>0$,
the following table gives the terms in $Z_n C(\lambda)$. Each
available change occurs once, with the resulting rows sorted.
\begin{center}
\begin{tabular}{@{}ll@{}}
 \toprule
 Change & Coefficient\\
 \midrule
 Increase $j\ge0$ to $j+1$ & $[b_{j+1}+1]_q$\\
 Decrease $j\ge2$ to $j-1$ & $[b_{j-1}+1]_q$\\
 Decrease one to zero & $[2z+2]_q$\\
 Leave the type unchanged & $q^z-q^n$\\
 \bottomrule
\end{tabular}
\end{center}

To prove the rule we first multiply the spherical symmetrization
by the orbit sum of the weights $\pm e_i$. For a positive block of equal rows,
pairing terms exchanged by a simple reflection gives a factor $q$
for each interchange needed to move a changed row to its ordered
position. The placements therefore give $[b_j]_q$. This cancels
the corresponding factor of the old stabilizer polynomial, leaving
the bracket for the enlarged block. The zero block contributes
$\prod_{i=1}^z[2i]_q$ to the stabilizer, giving $[2z+2]_q$ when
a one becomes zero. Within the zero block we apply the last
reflection after moving a decrement to the end. In the unnormalized
symmetrization, pairing the two terms of the short root gives
\[
       \Sym(-1)-q\Sym(1)=-(1-q)\Sym(0)
\]
with all other exponents fixed. The increments and reflected
decrements together give $[z]_q(1+q^z)=[2z]_q$ before the stabilizer
adjustment, with diagonal correction $-(1-q)[z]_q=q^z-1$.
Setting $\lambda=0$ shows that $Z_n$ adds the constant $1-q^n$ to
the orbit sum, proving the table.

\subsection{The invariant character and the two moment formulas}\label{app:interpolate}

For $\Sp_4$ the trivial value at $(x,y)$, $x\ge y$, is the normalized
Cartan index
\[
 p^{2x+y}
 \begin{cases}
  1 & x=0,\\
  (1+q)(1+q^2) & x>0,\quad y=0\ \text{or}\ y=x,\\
  (1+q)^2(1+q^2) & x>y>0 .
 \end{cases}
\]
For the $\Sp_2$ rows evaluated at $t$ the recurrence is
\[
 \begin{aligned}
 T_0&=1,\qquad T_1=s-1-q,\qquad T_2=(T_1-1+q)T_1-1-q,\\
 T_{j+1}&=(T_1-1+q)T_j-T_{j-1}\qquad (j\ge2).
 \end{aligned}
\]
These follow by turning two edges in the tree. At distance zero the
backtracking coefficient is $1+q$ and at positive distance it is one.
The same-distance coefficient is $1-q$. Substitution in
\eqref{eq:compress} gives one term for each distinct choice $j$ in
$(a,b,c)$ with remaining entries $(x,y)$. The factor multiplying
the two values is $q^{3a+2b+c-2x-y-j}$.

We first compute the raw moments $r_i=R(L^i)$ for $L=Z$ or $Y_2$
by expanding the products in Weyl characters. For $B_3$ we use the
doubled Weyl vector $\varrho=(5,3,1)$. Folding sorts absolute values
in decreasing order, with sign given by the permutation sign times
the coordinate signs. Vectors with a zero coordinate or equal
absolute values contribute nothing.

The character expansion of $P_\lambda$ is a sum over subsets
$S$ of positive roots $e_i,e_i\pm e_j$ ($i<j$ for the
pairs). If $\varrho+2\lambda-2\sum_{\alpha\in S}\alpha$ folds to $v$
with sign $\varepsilon$, the contribution is $\varepsilon(-q)^{|S|}$
at $(v-\varrho)/2$. We divide the resulting list by its coefficient
at $\lambda$. This is the monic spherical symmetrization after multiplication by
the Weyl denominator. For a column the characters in the list are
exterior powers. Its weight multiplicities $W(w)$ are obtained by
summing the corresponding coefficients over subsets of
$\{0,\pm e_1,\pm e_2,\pm e_3\}$ of the prescribed sizes with sum $w$.

Initially $A$ is the list of character coefficients of the identity.
In each of the four successive multiplications the contribution
of every pair $\mu,w$ is obtained by folding $\varrho+2\mu+2w$ to $v$
and adding $\varepsilon A(\mu)W(w)$ at $(v-\varrho)/2$ in the new
list. This multiplies the Weyl numerator by the invariant weight
sum~\cite{FH}. We retain the new list for the next power. To recover
the moment we work on a copy, successively removing the
lexicographically largest type $\eta$ of nonzero coefficient $b$ by
subtracting $bP_\eta$. The sum of $bR(C(\eta))$ over these steps is $r_i$.
The two centered expressions are
\[
       r_2-r_1^2,\qquad r_4-4r_1r_3+6r_1^2r_2-3r_1^4 .
\]

To justify interpolation it remains to bound the degrees. With
$\htp(a,b,c)=3a+2b+c$, the orbit coefficient at dominant $\nu$
in $P_\lambda$ has $q$-degree at most
$\htp(\lambda)-\htp(\nu)$. Indeed, summing first over the stabilizer
in the Weyl symmetrization, we obtain from its positive roots the stabilizer
Poincar\'e factor, which cancels. The remaining factors run over
roots outside the subsystem, acted on by minimal coset representatives
$w$. In negative simple roots a factor for a positive image root
has constant one and subsequent coefficients $1-q$. A flipped root
has constant $q$ and subsequent coefficients $q-1$. The number of
flips is at most $\htp(\lambda)-\htp(w\lambda)$, since applying a
reduced word from right to left drops height by at least one at
each reflection. Indeed each inverted positive root outside the
stabilizer has positive integral coroot pairing with $\lambda$.
Each further nonconstant term drops height by at least one. This
proves the claimed bound.

The same bound holds for triangular inversion by telescoping. When
multiplying orbit sums, signed rearrangement bounds the height of a
dominant terminal weight by the sum of the initial heights. The
coefficient of $C(\eta)$ in the $i$th power here thus has degree at
most $5i-\htp(\eta)$.

In~\eqref{eq:compress} the $\Sp_2$ polynomial has degree at most $j$
in each of $q,s$. The $\Sp_4$ index factor contributes at most four
positive degrees in $q$ after removing $p^{2x+y}$. Hence $r_i$ has upper
$q$-degree at most $5i+4$. Its lower exponent is at least $-i$.
Indeed assigning $c,b,a$ to the plane gives leading $p$-exponents
$a,a+c-b,2b+c-2a$ respectively, all at most $a\le i$. The degree
in $s$ is at most $i$. Centering and multiplying by $q^4$ therefore
give polynomials of degree at most $4+20+16=40$ in $q$ and at most four
in $s$. The right sides obey the same bounds.

We can therefore check the identities by rational evaluation. At
$q=1/n$, $2\le n\le42$, the maximum absolute residuals
in~\eqref{eq:Zmom} and~\eqref{eq:Ymom} after clearing by $q^4$ are
given below. The function \texttt{moment\_identity\_certificate}
evaluates the sums above over the rationals.
\begin{center}
\begin{tabular}{@{}clrrr@{}}
 \toprule
 Column & $s$ & Nodes & Second residual & Fourth residual\\
 \midrule
 $Z$   & $0,1,2,3,4$ & 205 & 0 & 0\\
 $Y_2$ & $0$         &  41 & 0 & 0\\
 \bottomrule
\end{tabular}
\end{center}
The $41$ distinct values of $q$ and five values of $s$ suffice for
$Z$. For $Y_2$ the same $q$ values suffice at $s=0$.
Composite denominators are legitimate here because the residuals
are polynomials. This proves both specialized identities.

For $Z$ we can also compute the ambient products directly from
the empty type in rank three by four applications of the rule in
Appendix~\ref{app:pieri}. For each terminal type we assign each
distinct row $j$ in turn to the plane, including zero when present.
If the remaining positive rows form $\alpha$ of length $l$ with
multiplicities $b_j$, their
trivial value is
\[
 q^{-\rho_2\cdot\alpha}
 \frac{\prod_{i=0}^{l-1}[4-2i]_q}
      {\prod_{j>0}\prod_{i=1}^{b_j}[i]_q},
\]
equivalently the index above. With $T_j$ for the plane we use the
same centered combinations. The function
\texttt{first\_column\_certificate} evaluates both residuals
in~\eqref{eq:Zmom} at $q=1/d$, $2\le d\le162$, and
$s=0,1,2,3,4$. They vanish at all $805$ nodes. The degree bounds
above suffice. Alternatively each step adds at most five degrees
in $q$, the largest degree in the multiplication table. At order
$i$ the type has size at most $i$, so the exponent from compression
and the degree monomial lies between $-i$ and $3i$. The index
polynomial and plane row add at most $4$ and $i$ more degrees.
After centering and multiplication by $q^4$ this gives the alternative
bounds $4+4(5+3+4+1)=56$ in $q$ and four in $s$.

\section*{Author Contributions / AI Disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}